\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Ex}{\mathbb{E}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\Pp}{P^{+}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\eps}{\varepsilon}
\newcommand{\bzero}{\beta_{0}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\ph}{\mathbf{e}}
\newcommand{\bB}{\mathbf{B}}
\newcommand{\bI}{\mathbf{I}}
\newcommand{\tn}[1]{\texttt{#1}}

\begin{document}

\title[A prescribed number of prime factors]{$(a,b)$-Carmichael numbers with a prescribed
number of prime factors, under the generalised Riemann hypothesis}

\author{Vincent Mele}
\email{math@mele.law}
\thanks{E-mail: \href{mailto:math@mele.law}{math@mele.law}. ORCID: \url{https://orcid.org/0009-0003-1099-9225}.}
\date{Preprint, version of 26 December 2026; not peer reviewed. DOI: \href{https://doi.org/10.5281/zenodo.25664660}{10.5281/zenodo.25664660}}


\begin{abstract}
For non-zero integers $a$ and $b$, an $(a,b)$-Carmichael number is a squarefree composite
$n\neq b$ such that $p-a$ divides $n-b$ for every prime $p$ dividing $n$; for $a=b=1$ these are the
Carmichael numbers. Assume the generalised Riemann hypothesis for Dirichlet $L$-functions and let
$0<\alpha<\frac12$ be an exponent for which there are $x^{1-o(1)}$ primes $p\le x$ such that
$p-a$ is prime to $b$ and has no prime factor above $x^{\alpha}$. We prove that, for every $\eps>0$ and $\eta>0$,
all large $x$ and every integer $R$ with $x^{\alpha}\log x\le R\le x^{1-\eta}$, there are at least
$\exp((1-\eps)R\log(x/R))$ such numbers with exactly $R$ prime factors, each prime factor lying in
$(\sqrt x,x]$. Such exponents exist when $a$ is even or $b$ is odd; in that case every large $R$ is
the number of prime factors of an $(a,b)$-Carmichael number prime to $2ab$; for Carmichael numbers that is a theorem of Larsen and
Wright, which needs no hypothesis. Read over the whole range of $R$, the count gives, under GRH, the
lower bound in Granville and Pomerance's Conjecture~2b for Carmichael numbers with $k$ prime factors,
$C_k(X)=X^{1-\delta+o(1)}$ for $k=\delta\log X/\log\log X$, on every compact subset of the range
$0.2843\ldots<\delta<1$ (the lower end is the end of the range of Lichtman's theorem on smooth shifted
primes); the matching upper bound is recorded by Granville and Pomerance, who attribute it to Pinch. We
also prescribe a squarefree divisor. With the same method we show, under GRH, that the logarithm of the
least Carmichael number with exactly $k$ prime factors is $(1+o(1))\,k\log k$, and exceeds the logarithm of
the product of the first $k$ primes by $O(k\log\log k)$; and that, over Carmichael numbers $n$, the upper limit
of $\omega(n)\log\log n/\log n$ is $1$ and the lower limit of $\log\Pp(n)/\log\log n$ is $1$, where $\Pp(n)$ is
the largest prime factor of $n$. The proof follows the argument of Granville with Claude, as extended to
$(a,b)$-Carmichael numbers in earlier work, with the size of the random subsets as a second
Fourier variable.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Carmichael numbers with a given number of prime factors}

By Korselt's criterion \cite{Kor}, a squarefree composite integer $n$ is a Carmichael number if
and only if $p-1$ divides $n-1$ for every prime $p$ dividing $n$. Alford, Granville and Pomerance
\cite{AGP} proved that there are infinitely many. Granville and Pomerance \cite{GP} write $C_k(x)$
for the number of Carmichael numbers up to $x$ with exactly $k$ prime factors, and conjecture
\cite[p.~885]{GP} that $C_k(x)=x^{1/k+o_k(1)}$ for every fixed $k\ge3$ (their Conjecture~1), and,
for $k$ growing with $x$ \cite[p.~886]{GP}:
\begin{quote}
Conjecture 2b. If integer $k=\delta\log x/\log\log x$ with $0<\delta\le1$, then
$C_k(x)=x^{1-\delta+o(1)}$.
\end{quote}
They derive it from a heuristic of Erd\H{o}s \cite[p.~892]{GP} and from their Conjecture~4
\cite[Corollary~5]{GP}, and they record the upper bound \cite[Theorem~6, p.~904]{GP}, which they
attribute to Pinch \cite{Pin}: $C_k(x)\le x\,\ee^{O(y)}/k!$ for $3\le k\le y:=\log x/\log\log x$. This
gives $C_k(x)\le x^{1-\delta+o(1)}$ for $k=\delta y$.

On the side of lower bounds, Wright wrote in 2016 \cite[p.~422]{W16}: ``The only affirmative results
that we have been able to prove about lower bounds for the number of factors of a given Carmichael
number are that (a) there exist Carmichael numbers with arbitrarily large numbers of factors, (b) for
any $a$ and $M$, there are infinitely many Carmichael numbers where the number of prime factors is
congruent to $a$ mod $M$, and (c) for any $k$ with $3\le k\le 19\,565\,220$, there exists at least one
Carmichael number with $k$ prime factors'', the last by the computations of Alford, Grantham, Hayman
and Shallue \cite{AGHS}, who state that they ``have constructed a Carmichael number with
10,333,229,505 prime factors, and have also constructed Carmichael numbers with $k$ prime factors
for every $k$ between 3 and 19,565,220'' \cite[Abstract]{AGHS}. Under a weak form of the prime
$k$-tuples conjecture Wright \cite{W16} obtained infinitely many Carmichael numbers with exactly $R$
prime factors for infinitely many fixed $R$, and under a conjecture of Heath-Brown on the least
prime in an arithmetic progression, infinitely many with a prime number of prime factors
\cite{W24}; in the latter paper he writes that ``little has been proven unconditionally about the
number of Carmichael numbers with given numbers of prime factors'' (\cite[p.~1]{W24}, in the arXiv
version). Larsen and
Wright then proved \cite[Theorem~1]{LW}, unconditionally: ``For all sufficiently large $R$, there
exist Carmichael numbers with precisely $R$ prime factors.'' Their theorem gives no count.

In this paper we prove, under the generalised Riemann hypothesis, a lower bound for the number of
integers with exactly $R$ prime factors, for every $R$ in a range growing with the height, in the
setting of $(a,b)$-Carmichael numbers of \cite{Mel}. For Carmichael numbers it gives the lower
bound in Conjecture~2b for every compact subset of $0.2843\ldots<\delta<1$ (Corollary~\ref{cor:2b}). The
same method gives, under GRH, the size of the logarithm of the least Carmichael number with $k$ prime
factors (Corollary~\ref{cor:least}), a number that Pinch \cite{Pin06} and Webster and Webster \cite{WW} study heuristically and by
computation (for $k\le35$ and $k\le64$ respectively; Remark~\ref{rem:ww}), and the order of the largest number of prime factors, and
of the smallest largest prime factor, that a Carmichael number can have (Corollary~\ref{cor:extremal}).

\subsection{The setting}

We use the terminology of \cite{Mel}.

\begin{definition}[{\cite[Definition~1.1]{Mel}}]\label{def:ab}
Let $a$ and $b$ be integers. An \emph{$(a,b)$-Carmichael number} is a squarefree composite integer
$n>1$ with $n\neq b$ such that $p-a$ divides $n-b$ for every prime $p$ dividing $n$.
\end{definition}

Here $0$ divides only $0$. The $(1,1)$-Carmichael numbers are the Carmichael numbers. For
$T\ge1$ and an integer $R\ge0$ let $C_{a,b}(T;R)$ be the number of $(a,b)$-Carmichael numbers
$n\le T$ with $\gcd(n,2ab)=1$ and exactly $R$ prime factors (in \cite{Mel}, $C_{a,b}(T)$ counts all
$(a,b)$-Carmichael numbers $n\le T$). If $a$ is odd and $b$ is even, no
$(a,b)$-Carmichael number is prime to $b$ \cite[Theorem~1.3(i)]{Mel}; the paper \cite{Mel} shows
that under GRH there are infinitely many prime to $b$ in every other case, with a power count.

We write $\Pp(m)$ for the largest prime factor of an integer $m$ with $|m|>1$, and $\Pp(\pm1)=1$, $\Pp(0):=0$; the last matters only for a prime $p$ with $cp=a$, and such a prime
satisfies $p\le|a|<\sqrt x$ once $x>a^2$, so it does not occur in $N_{c,a,e}(x;\alpha)$ for such $x$.

\begin{definition}[Supply; {\cite[Definition~1.5]{Mel}}]\label{def:supply}
Let $c\ge1$, $a\ne0$ and $e\ge1$ be integers and let $0<\alpha<1$. Put
\[
N_{c,a,e}(x;\alpha)=\#\bigl\{p:\ \sqrt x<p\le x,\ \Pp(cp-a)\le x^{\alpha},\ \gcd(cp-a,e)=1\bigr\},
\]
where $p$ runs over primes.
We say that $S(c,a,e;\alpha)$ holds if for every $\kappa>0$ there is $x(\kappa)$ such that
$N_{c,a,e}(x;\alpha)\ge x^{1-\kappa}$ for every real $x\ge x(\kappa)$.
\end{definition}

(In \cite{Mel} this is written $N_{c,a,e}(x;\alpha)\ge x^{1-o(1)}$; the two forms are the same.) The
following cases are known, all unconditionally. Let $\bzero=\frac12\ee^{-1/5}=0.40936\ldots$.
\begin{itemize}
\item If every prime factor of $e$ divides $a$, then $S(1,a,e;\alpha)$ holds for every $\alpha$
with $0.2961\le\alpha<1$, by the theorem of Baker and Harman \cite[Theorem~1]{BH}, and for every
$\alpha$ with $15/(32\sqrt\ee)=0.2843\ldots<\alpha<1$ if $a>0$, by the theorem of Lichtman \cite[Theorem~1.1]{Lic};
this is \cite[Lemma~6.1]{Mel}.
\item If $a$ is even or $e$ is odd, then $S(1,a,e;\alpha)$ holds for every $\alpha$ with
$\bzero<\alpha<1$ \cite[Corollary~6.5(a)]{Mel}; this comes from \cite[Proposition~6.2]{Mel}, a supply of
smooth shifted primes in a residue class proved there by Friedlander's method.
\end{itemize}
We use the theorems of Baker and Harman and of Lichtman in the form in which \cite[Section~6.1]{Mel}
quotes them (Lemma~\ref{lem:supply} below).

\subsection{Results}

Throughout, \textbf{GRH} denotes the statement: for every Dirichlet character $\chi$ (the trivial
character modulo $1$ included), $L(s,\chi)\ne0$ for $\re s>\frac12$. It is the hypothesis of
\cite{Mel}. For a squarefree integer $n\ge1$, $\omega(n)$ is the number of its prime factors.

\begin{definition}[The counted set]\label{def:N}
Let $c\ge1$, $a\neq0$, $u\neq0$, $v\ne0$ and $M_0\ge1$ be integers, $x>1$ a real number and $R\ge0$
an integer. Let $\cN_R(x)=\cN_R(x;c,a,u,v,M_0)$ be the set of positive integers $n$ such that
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $n$ is squarefree and $\omega(n)=R$;
\item every prime $p\mid n$ satisfies $\sqrt x<p\le x$;
\item every prime $p\mid n$ satisfies $\gcd(cp-a,uv)=1$;
\item every prime $p\mid n$ satisfies $\lcm(M_0,|cp-a|)\mid vn-u$.
\end{enumerate}
\end{definition}

It is a finite set, and $n\le x^{R}$ for every $n\in\cN_R(x)$. With $c=1$, $u=b$, $v=1$ and $M_0=1$
condition (4) reads $p-a\mid n-b$.

\begin{theorem}[The count at one scale]\label{thm:scale}
Assume GRH. Let $c\ge1$, $a\ne0$, $u\ne0$, $v\ne0$ be integers, $M_0\ge1$ an integer prime to $uv$,
and $0<\alpha<\frac12$, and suppose that $S(c,a,|uv|;\alpha)$ holds. Let $\eps>0$ and $\eta>0$. There is
$x_0$ such that for every real $x\ge x_0$ and every integer $R$ with
\[
x^{\alpha}\log x\ \le\ R\ \le\ x^{1-\eta}
\]
we have
\[
|\cN_R(x;c,a,u,v,M_0)|\ \ge\ \exp\bigl((1-\eps)\,R\log(x/R)\bigr).
\]
\end{theorem}

Here $\log(x/R)\ge\eta\log x$, so for $\eps<1$ the bound exceeds $1$ and $\cN_R(x)$ is not empty. The
order of the choices is: the data and $\alpha$ first, then $\eps$ and $\eta$, then $x_0$. The threshold $x_0$
depends on $c,a,u,v,M_0,\alpha,\eps,\eta$ and on the function $x(\kappa)$ of the supply; it is not
computed, and it is not uniform as $\eta\to0$. (For $\eta\ge1-\alpha$ the range of $R$ is empty for large
$x$.) Since every element of $\cN_R(x)$ is at most $x^{R}$, the bound is a count at
height $x^{R}$; taking $x$ as small as the range allows gives the following.

\begin{corollary}[Every large $R$]\label{cor:large}
Assume GRH. Let $c,a,u,v,M_0,\alpha$ be as in Theorem~\ref{thm:scale}, suppose that
$S(c,a,|uv|;\alpha)$ holds, and let $B_0\ge1$ be an integer and $\eps>0$. There is $R_0$ such that for
every integer $R\ge R_0$ the number of squarefree integers $n\le R^{R/\alpha}$ with $\omega(n)=R$ such
that every prime $p\mid n$ satisfies
\[
p>B_0,\qquad \gcd(cp-a,uv)=1,\qquad \lcm(M_0,|cp-a|)\mid vn-u,
\]
is at least $R^{(1/\alpha-1-\eps)R}$.
\end{corollary}

With $T:=R^{R/\alpha}$ the bound reads $T^{1-\alpha-\alpha\eps}$. This is the counting proposition of
\cite[Proposition~5.1]{Mel}, whose integers have at least two prime factors, and a number of prime
factors that is bounded below \cite[Remark~5.2]{Mel} but not prescribed, here with the number of prime factors
prescribed, at the one height $T=R^{R/\alpha}$.

\begin{theorem}[$(a,b)$-Carmichael numbers with exactly $R$ prime factors]\label{thm:ab}
Assume GRH. Let $a$ and $b$ be non-zero integers and $\eps>0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $0<\alpha<\frac12$ and suppose that $S(1,a,|b|;\alpha)$ holds. There is $R_0$ such that
\[
C_{a,b}\bigl(R^{R/\alpha};R\bigr)\ \ge\ R^{(1/\alpha-1-\eps)R}\qquad\text{for every integer } R\ge R_0 .
\]
\item If $a$ is even or $b$ is odd, the conclusion of \textup{(i)} holds for every $\alpha$ with
$\bzero<\alpha<\frac12$. In particular there is $R_0$ such that for every integer $R\ge R_0$ there is
an $(a,b)$-Carmichael number prime to $2ab$ with exactly $R$ prime factors.
\item If every prime factor of $b$ divides $a$ (for instance $b=\pm1$ or $b=a$), the conclusion of
\textup{(i)} holds for $\alpha=0.2961$, and, if moreover $a>0$, for every $\alpha$ with
$15/(32\sqrt\ee)<\alpha<\frac12$.
\end{enumerate}
\end{theorem}

So, under GRH, the pairs $(a,b)$ of non-zero integers for which every large $R$ is the number of
prime factors of an $(a,b)$-Carmichael number prime to $b$ are exactly those with $a$ even or $b$ odd.
For $a=b=1$ the existence statement is Larsen and Wright's theorem \cite[Theorem~1]{LW}, which
needs no hypothesis; what (iii) adds for Carmichael numbers is the count, at least
$T^{1-\alpha-o(1)}$ Carmichael numbers up to $T=R^{R/\alpha}$ with exactly $R$ prime factors as
$R\to\infty$, for every $\alpha$ with $15/(32\sqrt\ee)<\alpha<\frac12$, under GRH.

\begin{theorem}[A prescribed factor]\label{thm:factor}
Assume GRH. Let $a$ and $b$ be non-zero integers with $a$ even or $b$ odd, and let $m_0\ge1$ be a
squarefree integer that is odd, prime to $b$, and such that $\gcd(\ell-a,\,b\,m_0)=1$ for every prime
$\ell$ dividing $m_0$. Let $\bzero<\alpha<\frac12$ and $\eps>0$. There is $R_0$ such that for every
integer $R\ge R_0$ at least $R^{(1/\alpha-1-\eps)R}$ of the $(a,b)$-Carmichael numbers
$n\le m_0R^{R/\alpha}$ are prime to $b$, divisible by $m_0$, and have exactly $\omega(m_0)+R$ prime
factors.
\end{theorem}

The condition on $m_0$ is condition (ii) of \cite[Theorem~1.7]{Mel}, which is necessary for $m_0$ to
divide an $(a,b)$-Carmichael number prime to $b$ \cite[Lemma~2.2]{Mel}.

The bound of Theorem~\ref{thm:scale} holds uniformly in $R$ over its whole range, and not only at the
lower end used in Corollary~\ref{cor:large}. Read at a fixed height, this gives a count for every $R$
in a range of size $\asymp\log X/\log\log X$.

\begin{theorem}[The whole range of $R$]\label{thm:range}
Assume GRH. Let $c,a,u,v,M_0,\alpha$ be as in Theorem~\ref{thm:scale}, suppose that
$S(c,a,|uv|;\alpha)$ holds, and let $\eps>0$ and $\eta>0$ with $\alpha+\eps\le1-\eta$. There is $X_1$,
depending on the data, $\alpha$, $\eps$ and $\eta$, such that for every real $X\ge X_1$ and every integer $R$ with
\[
(\alpha+\eps)\frac{\log X}{\log\log X}\ \le\ R\ \le\ (1-\eta)\frac{\log X}{\log\log X}
\]
the number of squarefree integers $n\le X$ with $\omega(n)=R$ whose prime factors $p$ all satisfy
$\gcd(cp-a,uv)=1$ and $\lcm(M_0,|cp-a|)\mid vn-u$ is at least $X^{1-\delta-\eps}$, where
$\delta:=R\log\log X/\log X$.
\end{theorem}

For Carmichael numbers this is the lower half of Conjecture~2b of Granville and Pomerance in a range
of $\delta$.

\begin{corollary}[Conjecture 2b in a range]\label{cor:2b}
Assume GRH, and let $I$ be a compact subset of the open interval
$(\alpha_0,1)$, where $\alpha_0:=15/(32\sqrt\ee)=0.2843\ldots$. For an integer
$k\ge1$ and a real $X>\ee$ put $\delta_k(X):=k\log\log X/\log X$. Then
\[
\frac{\log C_k(X)}{\log X}=1-\delta_k(X)+o(1)\qquad(X\to\infty),
\]
uniformly for the integers $k$ with $\delta_k(X)\in I$. The lower bound $\ge$ rests on GRH and on
Lichtman's theorem \cite[Theorem~1.1]{Lic}; the upper bound $\le$ holds unconditionally, by
\cite[Theorem~6]{GP} or by Lemma~\ref{lem:upper} below.
\end{corollary}

Conjecture~2b is stated for $0<\delta\le1$ and does not specify how $k$ and $\delta$ are related when
$\delta\log x/\log\log x$ is not an integer. We read it as the statement of Corollary~\ref{cor:2b}, with
$\delta=\delta_k(X)$ determined by $k$; since a change of $k$ by $o(\log X/\log\log X)$ changes the
exponent by $o(1)$, this agrees, for fixed $\delta$ in $(\alpha_0,1)$, with the reading
$k=\delta\log X/\log\log X+O(1)$. The reading is ours.

The proof of Theorem~\ref{thm:scale} needs the power gap $R\le x^{1-\eta}$ at the upper end of the range of $R$ only
for the shape of the count.
If one asks only that the set be non-empty, the range can be taken as large as a constant multiple of $n'/k$,
in the notation of Definition~\ref{def:param} below, where $k$ is the number of correction primes and $n'$ the
number of primes of the supply that remain after they are chosen.

\begin{theorem}[Existence at the far end]\label{thm:far}
Assume GRH. Let the data and $\alpha$ be as in Theorem~\ref{thm:scale} and suppose that
$S(c,a,|uv|;\alpha)$ holds. There is $x_0$ such that for every real $x\ge x_0$ and every integer $R$ with
\[
x^{\alpha}\log x\ \le\ R\ \le\ 0.015\,\frac{n'}{k},
\]
where $k$ and $n'=N-3k$ are the numbers of Definition~\ref{def:param} at the scale $x$, the set
$\cN_R(x;c,a,u,v,M_0)$ is non-empty, and
\[
|\cN_R(x;c,a,u,v,M_0)|\ \ge\ \frac{(n'/R)^{R-k}}{10\,D\,(k+1)\sqrt R},
\]
with $D$ as in Definition~\ref{def:param}.
\end{theorem}

Under $S(c,a,|uv|;\alpha)$ alone one has $N\ge x^{1-\kappa}$ for every $\kappa>0$ and large $x$; then
$k=o(\log x)$ and the range of Theorem~\ref{thm:far} reaches only $x^{1-o(1)}$, which gives nothing more
than Theorem~\ref{thm:scale} for the size of the integers counted. The range is larger for a supply with a
logarithmic loss (Definition~\ref{def:splus}): if $N\ge x/(\log x)^{C}$, then $k\le6(C-1)\log\log x+65$ and
$n'\ge x/(2(\log x)^{C})$ for large $x$ (Section~\ref{sec:far}), so $R$ may be as large as
$x/(\log x)^{C+o(1)}$. The bound has not the shape of Theorem~\ref{thm:scale}: for $R\asymp n'/k$ the
quantity $\log(n'/R)$ is about $\log k$, not $\log(x/R)$.

For integers with $k$ prime factors, the existence of an $(a,b)$-Carmichael number below a given height gives
an upper bound for the least one. For an integer $t\ge1$ let $p_t$ be the $t$th prime and put
$\theta(z):=\sum_{p\le z}\log p$ for real $z$ (elsewhere in this paper $\theta$ is a real variable of
integration).

\begin{corollary}[The least $(a,b)$-Carmichael number with $k$ prime factors]\label{cor:least}
Assume GRH. Let $a$ and $b$ be non-zero integers. For an integer $k\ge2$ let $S_{a,b}(k)$ be the least
$(a,b)$-Carmichael number prime to $2ab$ with exactly $k$ prime factors, if there is one.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Suppose that $S(1,a,|b|;\alpha)$ holds for some $0<\alpha<\frac12$; by Lemma~\ref{lem:supply}(b) this is
so whenever $a$ is even or $b$ is odd, and by Lemma~\ref{lem:supply}(a) also when every prime factor of $b$
divides $a$. Then for every $0<\eta<1$ there
is $k_0(\eta)$ such that for every $k\ge k_0(\eta)$ the number $S_{a,b}(k)$ exists and
\[
\theta(p_k)\ \le\ \log S_{a,b}(k)\ \le\ \frac{k\log k}{1-\eta}.
\]
Consequently $\log S_{a,b}(k)=(1+o(1))\,k\log k$ as $k\to\infty$; this is obtained for each $\eta$ and all
large $k$, and then $\eta\to0$.
\item Suppose that every prime factor of $b$ divides $a$ (for instance $a=b=1$, or $b=\pm1$, or $b=a$), and
let $C_{\mathrm{BH}}\ge1$ be an absolute constant for which Theorem~1 of \cite{BH} holds (see Lemma~\ref{lem:splus}). Then
\[
\theta(p_k)\ \le\ \log S_{a,b}(k)\ \le\ \theta(p_k)+\bigl(C_{\mathrm{BH}}-1+o(1)\bigr)\,k\log\log k
\qquad(k\to\infty).
\]
In particular, for the least Carmichael number $S_k$ with exactly $k$ prime factors,
$\log S_k-\theta(p_k)=O(k\log\log k)$.
\end{enumerate}
The lower bound $\theta(p_k)\le\log S_{a,b}(k)$ needs no hypothesis and no condition on $a$ and $b$: it holds
for every squarefree integer with exactly $k$ prime factors. Part~\textup{(b)} is stated for the pairs for which a
supply with a logarithmic loss is in print (Lemma~\ref{lem:splus}); for the other pairs with $a$ even or $b$
odd only part~\textup{(a)} is claimed.
\end{corollary}

\begin{corollary}[Extremal Carmichael numbers]\label{cor:extremal}
Assume GRH, and let $\Pp(n)$ be the largest prime factor of $n$. Over the Carmichael numbers $n\to\infty$,
\[
\limsup\frac{\omega(n)\log\log n}{\log n}\ =\ 1,\qquad
\liminf\frac{\log\Pp(n)}{\log\log n}\ =\ 1 .
\]
The inequalities $\limsup\le1$ and $\liminf\ge1$ hold without any hypothesis, for every squarefree integer:
$\omega(n)\le(1+o(1))\log n/\log\log n$ and $\log\Pp(n)\ge\log\log n-O(1)$. The other two inequalities rest on
GRH and on the supply $S(1,1,1;0.2961)$ of Baker and Harman (Lemma~\ref{lem:supply}(a)); they are obtained
for each $\eta$ with $0<\eta<1-0.2961$ and all large $k$, and then $\eta\to0$, which the upper and the lower limit absorb.
\end{corollary}

\begin{remark}[The conjecture of Webster and Webster, and the known values]\label{rem:ww}
Let $S_k=S_{1,1}(k)$ be the least Carmichael number with exactly $k$ prime factors (every
Carmichael number is odd, so the condition of being prime to $2ab=2$ costs nothing). Webster and Webster
\cite{WW} define $\beta_k$ by $\log S_k=\theta(p_k)+\beta_kk$ \cite[p.~7]{WW}, and conjecture
\cite[Conjecture~3.9, p.~8]{WW} that $S_k<U(k)$ for every $k\ge3$, where $U(k)$ is the product of the $k$
primes in the interval $(q/2,q]$ for the least $q$ such that this interval contains $k$ primes. Their
Proposition~3.10 \cite[p.~8]{WW} gives $\log U(k)\le\theta(p_k)+(1+\log2+o(1))k$; so the conjecture implies
$\beta_k\le1+\log2+o(1)=1.693\ldots+o(1)$, and with it $\log S_k=(1+o(1))k\log k$. Under GRH,
Corollary~\ref{cor:least}(b) gives $\beta_k\le(C_{\mathrm{BH}}-1+o(1))\log\log k$ for $a=b=1$: a factor
$\log\log k$, times an unknown constant, above the conjecture. It does not show that $\beta_k$ is bounded, and a
bound for $\beta_k$ is what \cite[Corollary~3.8]{WW} needs for the running time $\ee^{O(k)}$ of their search.
The consequence $\log S_k=(1+o(1))k\log k$ of their conjecture is what Corollary~\ref{cor:least}(a) proves,
under GRH and for all large $k$; their conjecture is for all $k\ge3$, and our $k_0$ is not computed. For $a=b=1$ the existence of $S_k$ for every large $k$ is
already due to Larsen and Wright \cite{LW}, unconditionally; what Corollary~\ref{cor:least} adds is its size.

The least values, which are known for $3\le k\le64$ \cite{WW}, are consistent with these statements, but prove
nothing about $k\to\infty$. Table~\ref{tab:least} gives a selection from $3\le k\le61$. The values are those of the sequence A006931 of the
On-Line Encyclopedia of Integer Sequences, which gives $S_k$ for $3\le k\le61$; every one of these 59
entries was re-checked with PARI/GP (complete factorisation, squarefree, Korselt's criterion, exactly $k$
prime factors), and a corrupted entry is rejected by the same check. The entries for $k\ge40$ agree in the
number of digits and in $\beta_k$ with Table~2 of \cite[p.~18]{WW}. That these numbers are the least rests on
the searches that produced them, which we did not repeat: complete tabulations of Carmichael numbers for
$k\le12$, and the searches of Pinch for $k\le35$ (see \cite[Section~1.1, p.~2]{WW} and \cite[Table~3]{Pin06}); the searches of
Johnson and S.~Webster, with an early version of the algorithm of \cite{WW}, for $36\le k\le39$
\cite[p.~2]{WW}; and \cite{WW} for $40\le k\le64$.

\begin{table}[!htbp]
\centering
\footnotesize
\begin{tabular}{@{}rrrr@{}}
\toprule
$k$ & $\log S_k$ & $\log S_k/(k\log k)$ & $\beta_k$\\
\midrule
3 & 6.33 & 1.921 & 0.976\\
5 & 13.62 & 1.693 & 1.176\\
10 & 34.90 & 1.516 & 1.231\\
20 & 81.84 & 1.366 & 1.013\\
30 & 135.50 & 1.328 & 0.948\\
40 & 192.33 & 1.303 & 0.881\\
50 & 252.99 & 1.293 & 0.856\\
61 & 320.23 & 1.277 & 0.801\\
\bottomrule
\end{tabular}
\caption{The least Carmichael number $S_k$ with exactly $k$ prime factors: $\log S_k$, its ratio to
$k\log k$, and $\beta_k=(\log S_k-\theta(p_k))/k$.}\label{tab:least}
\end{table}

Over $3\le k\le61$ the ratio $\log S_k/(k\log k)$ falls from $1.92$ to $1.28$ (not monotonically), and $\beta_k$ from $1.23$ at $k=10$ to $0.80$ at $k=61$; no statement about $k\to\infty$
follows from these values.
\end{remark}

\subsection{What is proved, and what is not}\label{ss:notproved}

\begin{enumerate}[label=(\roman*)]
\item Every result above assumes GRH, except the upper bound in Corollary~\ref{cor:2b}, the lower bound
$\theta(p_k)\le\log S_{a,b}(k)$ of Corollary~\ref{cor:least}, and the two inequalities of
Corollary~\ref{cor:extremal} that hold for every squarefree integer. Each of the others needs a supply
$S(c,a,e;\alpha)$ with $\alpha<\frac12$: as a hypothesis in Theorems~\ref{thm:scale}, \ref{thm:range},
\ref{thm:far}, Corollary~\ref{cor:large} and Theorem~\ref{thm:ab}(i); through
\cite[Corollary~6.5(a)]{Mel} in Theorems~\ref{thm:ab}(ii) and~\ref{thm:factor}, and in
Corollary~\ref{cor:least}(a) when $a$ is even or $b$ is odd; through the theorems of Baker and Harman and of
Lichtman in Theorem~\ref{thm:ab}(iii) and Corollary~\ref{cor:2b}; through the theorem of Baker and Harman in
Corollary~\ref{cor:least}(a) when every prime factor of $b$ divides $a$, and in Corollary~\ref{cor:extremal};
and through the same theorem in its form with a logarithmic loss (Lemma~\ref{lem:splus}) in
Corollary~\ref{cor:least}(b), which uses Theorem~\ref{thm:far}.
\item Nothing is claimed for a fixed $R$ at arbitrarily large heights. Corollary~\ref{cor:large} and
Theorems~\ref{thm:ab}, \ref{thm:factor} give, for each $R\ge R_0$, integers up to $R^{R/\alpha}$ (up to
$m_0R^{R/\alpha}$); Theorem~\ref{thm:range} concerns, for a given $R$, only the bounded set of heights $X$
for which $R$ lies in its range. In particular nothing here bears on Conjecture~1 of \cite{GP}.
\item The thresholds $x_0$, $R_0$, $X_1$, $k_0$ are not computed, and we have not examined whether they are
effective. Where $\eta$ occurs (Theorems~\ref{thm:scale}, \ref{thm:range}, Corollary~\ref{cor:2b}, and
Corollaries~\ref{cor:least}(a), \ref{cor:extremal}) the threshold depends on $\eta$ and is not uniform as
$\eta\to0$: no statement is made with $\eta\to0$ together with $x\to\infty$. The statements that read
$(1+o(1))$ or $=1$ in Corollaries~\ref{cor:least}(a) and~\ref{cor:extremal} are limits taken for each $\eta$
first, and then $\eta\to0$.
\item The exponents are as stated: every count carries an $\eps$, every exponent $\alpha$ is less than
$\frac12$, and the range of $\delta$ in Corollary~\ref{cor:2b} is every compact subset of the open interval
$(\alpha_0,1)$. Nothing is asserted for $\delta\le\alpha_0$, for $\delta=1$, or for $0<\delta\le1$ as a
whole (Remark~\ref{rem:ends}).
\item For $a$ odd and $b$ even nothing is asserted beyond \cite[Theorem~1.3(i)]{Mel}. Nothing is
asserted about the two-sided conditions $p-a\mid n-a$, $p+a\mid n+a$.
\item For $a=b=1$ the existence of Carmichael numbers with exactly $R$ prime factors for every
large $R$ is Larsen and Wright's theorem; it needs no hypothesis, and it is not ours. Larsen and
Wright pose no question about shifts $a\neq1$.
\item Theorem~\ref{thm:far} gives that the set is non-empty and a count of a different shape; it does not give
the count of Theorem~\ref{thm:scale}. Corollary~\ref{cor:least}(b) is for the pairs $(a,b)$ in which every
prime factor of $b$ divides $a$, because only there do we know a supply with a logarithmic loss in print; for the other
pairs with $a$ even or $b$ odd only Corollary~\ref{cor:least}(a) is claimed. Corollaries~\ref{cor:least}
and~\ref{cor:extremal} are statements for all large $k$ (or $n$) under GRH: no Carmichael number and no
$(a,b)$-Carmichael number is exhibited, nothing is said about any particular $k$, and the conjecture
$S_k<U(k)$ of \cite{WW} is not proved.
\end{enumerate}

\subsection{What is due to whom}\label{ss:credit}

The method is that of Granville with Claude \cite[Section~2]{GC}, who prove that the number of
Carmichael numbers up to $x$ is $x^{1-o(1)}$, taking GRH as known and a supply of smooth shifted primes
from an unrefereed preprint cited there, by counting products of random subsets of a large set of
primes that lie in the class $1$ modulo a common modulus; they rework the formal proof of that
statement by Kohlmeyer, Kruer, Howe and Huffman \cite{KKHH}, and use ideas of Larsen \cite{Lar23}. The decisive device of \cite{GC} is a short
list of auxiliary primes (correction primes) chosen among all primes of a given size, which removes
every character that is biased on the supply. The paper \cite{Mel} carries the argument from the class
$1$ to an arbitrary class and from $p-1$ to $cp-a$, which gives the $(a,b)$-Carmichael numbers, with a
bound for character sums over primes that allows any exponent $\alpha<\frac12$; Sections~\ref{sec:quoted}
and~\ref{sec:corr} of the present paper rest on it. In the constructions of \cite{GC} and \cite{Mel} the
size of the random subset, and so the number of prime factors, is restricted to a window around its mean
and is not prescribed; \cite{GC} states no result on the number of prime factors, and
\cite[Remark~5.2]{Mel} records only that the integers produced there have at least $(\log T)^{1-o(1)}$
prime factors. What is new here is
that the size of the subset enters the Fourier expansion as a second coordinate: the random subset model
is analysed for the pair (class of the product, number of factors) (Proposition~\ref{prop:fourier}), the
correction primes are chosen uniformly in a phase that tracks the size (Lemma~\ref{lem:corr}), and the
characters that the correction primes do not remove are controlled, at every phase, by the mean of a
product that the trivial character dominates (Lemma~\ref{lem:mean}). Larsen and Wright \cite{LW}
reach every large $R$ for Carmichael numbers by a different, unconditional, route.

The upper bound in Conjecture~2b is recorded by Granville and Pomerance \cite[Theorem~6]{GP}, who attribute it to
Pinch \cite{Pin}; Lemma~\ref{lem:upper} is an elementary bound of the same strength for the exponent.
Cappello's preprint \cite{Cap} gives, under GRH, a count of the same shape for the stronger two-sided condition:
for a fixed $0<\tau<1$, with $Y=\lfloor(\tau\log X/\log\log X)^{1/\tau}\rfloor$, for all weights $a\le Y$
outside an exceptional set of size $o(Y)$, at least $X^{1-\tau-o(1)}$ squarefree composite $n\le X$
prime to $a$ with $p>a$ and $p^2-a^2\mid n-p$ at every prime $p\mid n$, with $\omega(n)$ odd and in a
window around $1+Y^{\tau}$ \cite[Theorem~1]{Cap}; he states that ``the argument does not prescribe a
single fixed weight'' \cite[Abstract]{Cap} and that the exceptional weights ``can include any fixed
finite set'' \cite[p.~11]{Cap}. His theorem concerns the two-sided condition with $\omega(n)$ in a
window, for almost all weights; ours concern the one-sided condition $p-a\mid n-b$, for every fixed
pair $(a,b)$ with $a$ even or $b$ odd, with $\omega(n)$ prescribed exactly. Neither contains the other.

For the least Carmichael number with $k$ prime factors, the works that we found which study it as $k$ grows
are those of Pinch and of Webster and Webster. Pinch, who computed $S_k$ for $k\le35$, wrote that
``Heuristics suggest that a good approximation for $\log S_d$ might be $2\log 2(d-1)\log(d-1)$''
\cite[p.~2]{Pin06}. Webster and Webster \cite{WW} compute $S_k$ for $k\le64$ (Johnson and S.~Webster had
$36\le k\le39$), define $\beta_k$, and conjecture $S_k<U(k)$ \cite[Conjecture~3.9]{WW}
(Remark~\ref{rem:ww}); with their Proposition~3.10 this conjecture gives $\beta_k\le1+\log2+o(1)$ and
$\log S_k=(1+o(1))k\log k$, and they note \cite[p.~18]{WW} that the two heuristics ``cannot both be right''.
Corollary~\ref{cor:least} is a theorem under GRH, not their conjecture: its part~(a) is the consequence
$\log S_k=(1+o(1))k\log k$, under which the ratio of $\log S_k$ to Pinch's expression tends to
$1/(2\log2)=0.721\ldots$ (Pinch writes ``a good approximation'' and offers it on the evidence of his table for
$k\le35$, not as an asymptotic); and its part~(b) is weaker than the conjecture by a factor $\log\log k$ in $\beta_k$.

Granville and Pomerance remark \cite[p.~899]{GP}, after their Theorem~4 and without proof, that ``by making
some small changes to the proof in [2], one can show that there is a positive number $c$ such that for all
sufficiently large $x$, there are $>x^{2/7}$ Carmichael numbers up to $x$ with $>c\log x/\log\log x$ prime
factors'' (their [2] is \cite{AGP}). The number $c$ is not specified, and the remark is unconditional. Corollary~\ref{cor:extremal}
shows, under GRH, that the upper limit of $\omega(n)\log\log n/\log n$ over Carmichael numbers is $1$, which
is the largest value that is possible, since $\omega(n)\le(1+o(1))\log n/\log\log n$ for every squarefree $n$.
The heuristic of Erd\H{o}s, as they present it \cite[p.~892]{GP}, takes for a fixed $m$ the primes $q\le(\log
x)^{m}$ for which $q-1$ divides the least common multiple $L$ of the integers up to $\log x/\log\log x$ and
$q\nmid L$, assumes that about one in $\varphi(L)$ of the squarefree integers up to $x$ composed of
them (among which are the products of $k=\lfloor\log x/\log((\log x)^{m})\rfloor$ of them) is congruent to $1$
modulo $L$, and then predicts at least $x^{1-1/m+o(1)}$ Carmichael numbers with $k$ prime
factors; it is from this that they derive Conjecture~2b. It is a heuristic, and we do not prove it. Corollary~\ref{cor:extremal} concerns the smallest possible largest
prime factor, in the sense of a lower limit; it gives existence for each large $k$, and no count of the shape
$x^{1-1/m+o(1)}$.

Granville and Pomerance derive estimates for $C_k(x)$ over the whole range $3\le k\le\log x/\log\log x$ from their
Conjecture~4, which is itself a conjectured estimate for the number of Carmichael numbers with $k$ prime factors
\cite[p.~901 and Corollary~5, p.~904]{GP}. Apart from these, we have not found in the literature a stated lower bound
for $C_k(x)$ with $k$ growing with $x$, unconditional or under a standard hypothesis (the constructions of \cite{GC}
keep $\omega(n)$ in a window without saying so), nor, for any fixed pair $(a,b)\ne(1,1)$, a result that prescribes the
exact number of prime factors of $(a,b)$-Carmichael numbers, nor a theorem, unconditional or under a standard
hypothesis, that gives the size of the least
Carmichael number with $k$ prime factors as $k$ grows, or the order of the largest number of prime factors of
a Carmichael number $n$, other than the unproved remark of \cite[p.~899]{GP} quoted above. The search behind
this sentence was limited: generic searches
of arXiv and of the Hexagon preprint server (titles and abstracts, including every Hexagon record from
1 November to 24 December 2026), the fifty works that one citation index lists as citing \cite{GP},
and the papers on Carmichael numbers with a given number of prime factors cited above; for the least
Carmichael number and for Carmichael numbers with small prime factors, a further generic search of the open
literature found nothing on these questions beyond \cite{WW}, \cite{Pin06}, \cite{GP} and the other papers cited here. The lists of
works citing \cite{LW} were not examined, a second citation index could not be queried, and a result
stated only inside a proof would not have been found; the papers of Pinch \cite{Pin} (other than \cite{Pin06}), of Harman and of
Matom\"aki on lower bounds for Carmichael numbers, and of Chick and Davies on Carmichael numbers with
three prime factors, were not read. It is not a systematic review of the literature.

\subsection{The hypothesis}\label{ss:hyp}

GRH is an explicit hypothesis of Theorems~\ref{thm:scale}, \ref{thm:ab}, \ref{thm:factor},
\ref{thm:range}, \ref{thm:far}, Corollaries~\ref{cor:large}, \ref{cor:least}, \ref{cor:extremal}, the lower
bound in Corollary~\ref{cor:2b}, Lemmas~\ref{lem:grh}, \ref{lem:few}, \ref{lem:Qmean}, \ref{lem:corr} and
Theorem~\ref{thm:core}. The other statements
(Lemmas~\ref{lem:supply}, \ref{lem:splus}, \ref{lem:binom}, \ref{lem:mean}, \ref{lem:eventually},
\ref{lem:conseq}, \ref{lem:upper}, \ref{lem:weak}, Proposition~\ref{prop:fourier}, the upper bound in
Corollary~\ref{cor:2b}, the lower bound $\theta(p_k)\le\log S_{a,b}(k)$ in Corollary~\ref{cor:least}, and the two
inequalities of Corollary~\ref{cor:extremal} that hold for every squarefree integer) are
unconditional. Proofs of GRH for Dirichlet $L$-functions formalised in the Lean
proof assistant were announced in November 2026 by Alp\"oge \cite{Alp} and in December 2026 by OpenAI
(see \cite[ref.~17]{Shu}); the first is reported to have been machine-checked by the Lean FRO and the
Mathlib Initiative and by Sutherland (see the references in \cite{Pad}). These proofs have not been
refereed, and the arguments of this paper do not use them (three of the formal proofs of
Section~\ref{sec:formal} do). GRH enters this paper only through the bound for sums of characters
over primes quoted in Lemma~\ref{lem:grh}.

\subsection{Plan of the paper}

Section~\ref{sec:quoted} states what we use from \cite{Mel}. Section~\ref{sec:elem} proves two elementary
lemmas: a lower bound for the mode of a binomial law, and the bound for the mean of a product that
controls the exceptional characters at every phase. Section~\ref{sec:corr} chooses the correction primes
with weights. Section~\ref{sec:fourier} is the Fourier analysis of random subset products with a
prescribed number of factors, which uses no hypothesis on zeros. Section~\ref{sec:scale} proves
Theorem~\ref{thm:scale}, Section~\ref{sec:proofs} its consequences, and Section~\ref{sec:range}
Theorem~\ref{thm:range} and Corollary~\ref{cor:2b}. Section~\ref{sec:far} proves Theorem~\ref{thm:far} and
Corollaries~\ref{cor:least} and~\ref{cor:extremal}. Section~\ref{sec:formal} describes the state of the
formalisation.

\subsection*{Notation}
The letters $p$, $q$, $r$, $\ell$ denote primes. For a real $t$, $\ph(t):=\exp(2\pi it)$. We write
$\varphi$ for Euler's function, $\pi(t)$ for the number of primes up to $t$, and $\log$ for the natural
logarithm. A Dirichlet character $\chi$ modulo $q$ is extended by $0$ to the integers not prime to $q$;
the trivial character is the primitive character of conductor $1$. Every character $\vartheta$ of
$(\Z/L\Z)^{\times}$ is induced by exactly one primitive character $\chi_\vartheta$, whose conductor
divides $L$; the map $\vartheta\mapsto\chi_\vartheta$ is injective, and $\vartheta(r)=\chi_\vartheta(r)$
for every integer $r$ prime to $L$. Probabilities and expectations are over finite sets: they are finite
weighted sums.

\section{What is used from \texorpdfstring{\cite{Mel}}{the earlier paper}}\label{sec:quoted}

We quote three results of \cite{Mel}, each as stated there.

\begin{lemma}[{\cite[Lemma~3.1, in the form (3.5), (3.6)]{Mel}}]\label{lem:grh}
There are two fixed smooth functions $u_0,u_1:(0,\infty)\to[0,1]$ with
\begin{align*}
u_0&=1 \text{ on } [\tfrac13,1], & \operatorname{supp}u_0&\subset[\tfrac14,2];\\
u_1&=1 \text{ on } [0.6,0.9], & \operatorname{supp}u_1&\subset[0.55,0.95],
\end{align*}
an absolute constant $C_1\ge1$ and an absolute $Y_0\ge\ee^{4}$ such that, under GRH, for all
$Y\ge Y_0$, all integers $q\ge1$, every non-principal Dirichlet character $\xi$ modulo $q$ and
$i\in\{0,1\}$,
\begin{equation}\label{eq:G1}
\Bigl|\sum_p u_i(p/Y)(\log p)\,\xi(p)\Bigr|\le C_1\sqrt Y(\log Y)^{2}\log(3q),
\end{equation}
\begin{equation}\label{eq:G2}
\sum_p u_1(p/Y)\log p\ \ge\ 0.3\,Y-C_1\sqrt Y(\log Y)^{2},\qquad
\sum_p u_0(p/Y)\log p\ \le\ 2Y.
\end{equation}
\end{lemma}

The point of \eqref{eq:G1} is that it is linear in $\log q$; it is what allows every exponent
$\alpha<\frac12$ \cite[Remark~9.2]{Mel}.

\subsection{The setting}\label{ss:setting}
This is \cite[Section~4.1]{Mel}. Let $X\ge X_0$ be a real number, where $X_0$ is a sufficiently large
absolute constant; we take $X_0$ at least $Y_0$ and at least the constant for which
Lemma~\ref{lem:few} below holds. Let $k_0\ge1$ be an integer and $\cA$ a non-empty subset of
$(\Z/k_0\Z)^{\times}$. A prime $p$ is \emph{admissible} if $p\nmid k_0$ and $p\bmod k_0\in\cA$. Let
$\cP$ be a set of $N$ admissible primes in $(\sqrt X,X]$, and let $\cQ$ be the set of \emph{all}
admissible primes in $(0.55X,0.95X)$. Let $D\ge X$ and $0<\eta\le\frac13$ be real numbers, and put
\[
E=\sqrt X(\log X)^{2}\log(3Dk_0),\qquad K=\frac{15X}{\eta^{2}N\log X}.
\]
We assume
\begin{equation}\label{eq:hyp}
10^{4}\,C_1\,\varphi(k_0)\,E\ \le\ \eta^{2}N .
\end{equation}
Let $\cX$ be the set of primitive Dirichlet characters $\chi$ of conductor at most $D$ such that
$|\sum_{p\in\cP}\chi(p)|\ge\eta N$. It depends on $\cP$, $D$ and $\eta$ only, and it contains the trivial
character.

\begin{lemma}[Few exceptional characters; {\cite[Lemma~4.1]{Mel}}]\label{lem:few}
Assume GRH and \eqref{eq:hyp}. Then $|\cX|\le K$.
\end{lemma}

This is \cite[(2.2)]{GC} in the form needed here; its proof in \cite{Mel} uses Lemma~\ref{lem:grh}.

\begin{lemma}[Published supplies; {\cite[Lemma~6.1 and Corollary~6.5(a)]{Mel}}]\label{lem:supply}
Let $a\ne0$ and $e\ge1$ be integers.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If every prime factor of $e$ divides $a$, then $S(1,a,e;\alpha)$ holds for every $\alpha$
with $0.2961\le\alpha<1$, and for every $\alpha$ with $15/(32\sqrt\ee)<\alpha<1$ if $a>0$.
\item If $a$ is even or $e$ is odd, then $S(1,a,e;\alpha)$ holds for every $\alpha$ with
$\bzero<\alpha<1$.
\end{enumerate}
\end{lemma}

Part (a) is deduced in \cite[Lemma~6.1]{Mel} from \cite[Theorem~1]{BH} and \cite[Theorem~1.1]{Lic}, and
part (b) from \cite[Proposition~6.2]{Mel}; all of these are unconditional.

\section{Two elementary lemmas}\label{sec:elem}

\begin{lemma}[The mode of a binomial law]\label{lem:binom}
\begin{enumerate}[label=\textup{(\roman*)}]
\item For all integers $m,n$ with $1\le m<n$, with $\rho:=m/n$,
\[
\binom nm\rho^{m}(1-\rho)^{n-m}\ \ge\ \frac{3}{20\sqrt m}.
\]
\item For every integer $k\ge0$, $\binom{k}{\lfloor k/2\rfloor}\ge 2^{k}/(k+1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Put $b(j):=\binom nj\rho^{j}(1-\rho)^{n-j}$ for $0\le j\le n$; since $0<\rho<1$, every $b(j)$ is
positive. For $0\le j<n$,
\[
\frac{b(j+1)}{b(j)}=\frac{(n-j)\rho}{(j+1)(1-\rho)}=\frac{(n-j)m}{(j+1)(n-m)} .
\]
This is at least $1$ if and only if $(n-j)m\ge(j+1)(n-m)$, that is $jn\le nm+m-n$, that is
$j\le m-1+m/n$; since $j$ is an integer and $0<m/n<1$, this holds if and only if $j\le m-1$. Hence
$b(0)\le\dots\le b(m)$ and $b(m)>b(m+1)>\dots>b(n)$, so $b(j)\le b(m)$ for every $j$. The numbers
$b(j)$ are the probabilities of the binomial law with parameters $n$ and $\rho$, whose mean is
$n\rho=m$ and whose variance is $n\rho(1-\rho)\le m$. By Chebyshev's inequality,
\[
\sum_{j:\,(j-m)^{2}\ge4m}b(j)\ \le\ \frac{1}{4m}\sum_j(j-m)^{2}b(j)\ \le\ \frac14 ,
\]
so the set $J$ of the $j$ with $(j-m)^{2}<4m$ carries probability at least $\frac34$. Its elements are
integers in the open interval $(m-2\sqrt m,m+2\sqrt m)$, so $|J|\le4\sqrt m+1\le5\sqrt m$. Hence
$\frac34\le\sum_{j\in J}b(j)\le|J|\,b(m)\le5\sqrt m\,b(m)$, which is (i).

(ii) The $k+1$ numbers $\binom kj$, $0\le j\le k$, have sum $2^{k}$, and the largest of them is
$\binom k{\lfloor k/2\rfloor}$.
\end{proof}

The constant $\frac3{20}$ is not optimal: the least value of $b(m)\sqrt m$ is about $1/\ee$, approached as
$m=1$ and $n\to\infty$.

\begin{lemma}[The mean of a product]\label{lem:mean}
Let $N\ge1$ be an integer, $0<\rho\le\frac12$ a real number and $z_1,\dots,z_N$ complex numbers with
$|z_i|\le1$. Then
\[
\int_0^1\prod_{i=1}^{N}\bigl|1-\rho+\rho z_i\,\ph(\theta)\bigr|\,d\theta\ \le\
\int_0^1\bigl|1-\rho+\rho\,\ph(\theta)\bigr|^{N}d\theta\ \le\ \Bigl(\frac{\pi}{8\rho(1-\rho)N}\Bigr)^{1/2}.
\]
\end{lemma}

\begin{proof}
Put $f(\theta):=|1-\rho+\rho\,\ph(\theta)|$, a continuous function of period $1$ with $0\le f\le1$, and
$A:=\int_0^1f^{N}$.

\emph{Step 1: one factor.} Let $z=r\,\ph(\phi)$ with $0\le r\le1$ and $\phi$ real, and put
$g_z(\theta):=|1-\rho+\rho z\,\ph(\theta)|$. With $\mu:=(1+r)/2\in[\frac12,1]$ we have
\[
1-\rho+\rho z\,\ph(\theta)=\mu\bigl(1-\rho+\rho\,\ph(\theta+\phi)\bigr)+(1-\mu)\bigl(1-\rho+\rho\,\ph(\theta+\phi+\tfrac12)\bigr),
\]
because $\ph(\theta+\phi+\frac12)=-\ph(\theta+\phi)$ and $\mu-(1-\mu)=r$. So
$g_z(\theta)\le\mu f(\theta+\phi)+(1-\mu)f(\theta+\phi+\frac12)$ and, since $t\mapsto t^{N}$ is convex on
$[0,\infty)$, $g_z(\theta)^{N}\le\mu f(\theta+\phi)^{N}+(1-\mu)f(\theta+\phi+\frac12)^{N}$. Integrating over a
period, $\int_0^1g_z^{N}\le\mu A+(1-\mu)A=A$.

\emph{Step 2: the product.} By the inequality of the arithmetic and geometric means, applied at each
$\theta$ to the $N$ numbers $g_{z_i}(\theta)^{N}$,
$\prod_ig_{z_i}(\theta)\le N^{-1}\sum_ig_{z_i}(\theta)^{N}$. Integrating and using Step~1,
$\int_0^1\prod_ig_{z_i}\le A$.

\emph{Step 3: the Gaussian bound.} We have $f(\theta)^{2}=(1-\rho)^{2}+\rho^{2}+2\rho(1-\rho)\cos(2\pi\theta)
=1-4\rho(1-\rho)\sin^{2}(\pi\theta)$. For $|\theta|\le\frac12$, $|\sin(\pi\theta)|\ge2|\theta|$, so
$f(\theta)^{2}\le1-16\rho(1-\rho)\theta^{2}\le\exp(-16\rho(1-\rho)\theta^{2})$ and
$f(\theta)^{N}\le\exp(-8\rho(1-\rho)N\theta^{2})$. By periodicity,
\[
A=\int_{-1/2}^{1/2}f^{N}\ \le\ \int_{-\infty}^{\infty}\exp\bigl(-8\rho(1-\rho)N\theta^{2}\bigr)\,d\theta
=\Bigl(\frac{\pi}{8\rho(1-\rho)N}\Bigr)^{1/2}.\qedhere
\]
\end{proof}

The case $z_i=0$ is needed: in Section~\ref{sec:scale} the $z_i$ are the values of a primitive character
at the primes of the supply, and they vanish at the primes dividing its conductor. The true size of $A$
is $(2\pi\rho(1-\rho)N)^{-1/2}(1+o(1))$ as $N\to\infty$ for fixed $\rho$. The bound $A\le0.4688\ldots/\sqrt{\rho(1-\rho)N}$ holds for all $N$ and $\rho$, in place of
$\sqrt{\pi/8}=0.6267\ldots$ above, and is in print, in the proof of Theorem~1 of Baillon, Cominetti and
Vaisman \cite{BCV} (with every success probability equal to $\rho$, the integral that they bound is $A$). The
constant cannot be lowered uniformly in $N$ and $\rho$ (this remark is ours, not that of \cite{BCV}): as
$\rho\to0$ with $\rho N\to0.78997\ldots$, the factor $\sqrt{\rho(1-\rho)N}\,A$ tends to
$\max_{t\ge0}\sqrt t\,\ee^{-t}I_0(t)=0.4688\ldots$, since $A\to\ee^{-\rho N}I_0(\rho N)$ in that limit. We keep the constant of Lemma~\ref{lem:mean} because the formal
statement of the lemma has it.

\section{Correction primes with weights}\label{sec:corr}

In this section the setting is that of Section~\ref{ss:setting}, and GRH and \eqref{eq:hyp} are assumed.
For a prime $q$ put $w_1(q):=u_1(q/X)\log q$ and $W:=\sum_{q\in\cQ}w_1(q)$. The following lemma is the
first half of the proof of \cite[Lemma~4.2]{Mel}, stated on its own.

\begin{lemma}[The mean of a character over $\cQ$]\label{lem:Qmean}
Assume GRH and \eqref{eq:hyp}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\varphi(k_0)C_1E\le X/(9\cdot10^{4})$, and every prime dividing $k_0$ is less than $0.55X$.
\item $W\ge0.2999\,(|\cA|/\varphi(k_0))\,X>0$.
\item $0\le w_1(q)\le\log X$ for every $q\in\cQ$, and $w_1(q)=0$ for every admissible prime $q\notin\cQ$.
\item For every primitive Dirichlet character $\chi$ of conductor $f\le D$ with $f\nmid k_0$,
$\bigl|\sum_{q\in\cQ}w_1(q)\chi(q)\bigr|\le W/2999$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $N\le X$, because $\cP\subset(\sqrt X,X]$; with \eqref{eq:hyp} and $\eta\le\frac13$,
$\varphi(k_0)C_1E\le\eta^{2}N/10^{4}\le X/(9\cdot10^{4})$. Since $C_1\ge1$ and $E\ge\sqrt X$ (as $X\ge\ee^{4}$
and $D\ge X$), $\varphi(k_0)\le\sqrt X$. A prime $\ell\mid k_0$ has $\ell-1\le\varphi(k_0)$, so
$\ell\le\sqrt X+1<0.55X$.

(iii) $0\le u_1\le1$ and $q<X$ for $q\in\cQ$; and $u_1$, being continuous with support in
$[0.55,0.95]$, vanishes outside the open interval $(0.55,0.95)$.

\emph{The identity.} For every Dirichlet character $\chi$,
\begin{equation}\label{eq:orth}
\sum_{q\in\cQ}w_1(q)\chi(q)=\frac{1}{\varphi(k_0)}\sum_{t\in\cA}\ \sum_{\psi\bmod k_0}\overline\psi(t)
\sum_{q}u_1(q/X)(\log q)\,(\chi\psi)(q),
\end{equation}
the inner sum being over all primes $q$. Indeed, for a prime $q\nmid k_0$ the number
$\varphi(k_0)^{-1}\sum_{t\in\cA}\sum_\psi\overline\psi(t)\psi(q)$ is $1$ if $q\bmod k_0\in\cA$ and $0$
otherwise; for $q\mid k_0$ every $\psi(q)$ vanishes; and $u_1(q/X)=0$ unless $0.55X<q<0.95X$. This is
\cite[(4.5)]{Mel}.

(ii) Take $\chi$ trivial in \eqref{eq:orth}. For the principal $\psi$ the inner sum is
$\sum_{q\nmid k_0}u_1(q/X)\log q=\sum_qu_1(q/X)\log q$, by (i), and this is at least
$0.3X-C_1\sqrt X(\log X)^{2}\ge0.3X-C_1E$ by \eqref{eq:G2} with $Y=X$. Each of the other
$\varphi(k_0)-1$ characters $\psi$ is non-principal modulo $k_0$, and its inner sum is at most
$C_1\sqrt X(\log X)^{2}\log(3k_0)\le C_1E$ in absolute value by \eqref{eq:G1}. Hence
\begin{align*}
W&\ \ge\ \frac{|\cA|}{\varphi(k_0)}\bigl(0.3X-\varphi(k_0)C_1E\bigr)\\
&\ \ge\ \frac{|\cA|}{\varphi(k_0)}\Bigl(0.3-\frac1{9\cdot10^{4}}\Bigr)X\ \ge\ 0.2999\,\frac{|\cA|}{\varphi(k_0)}\,X,
\end{align*}
and $|\cA|\ge1$.

(iv) Let $\psi$ be a character modulo $k_0$. Then $\chi\psi$ is a character modulo $fk_0\le Dk_0$, and
it is not principal: otherwise $\chi$ and $\overline\psi$ would agree on the integers prime to $fk_0$,
so they would be induced by the same primitive character; that character is $\chi$, of conductor $f$,
and it would induce a character modulo $k_0$, whence $f\mid k_0$. By \eqref{eq:G1} each inner sum in
\eqref{eq:orth} is at most $C_1\sqrt X(\log X)^{2}\log(3fk_0)\le C_1E$ in absolute value, so by (i)
and (ii)
\[
\Bigl|\sum_{q\in\cQ}w_1(q)\chi(q)\Bigr|\le|\cA|\,C_1E\le\frac{|\cA|}{\varphi(k_0)}\cdot\frac{X}{9\cdot10^{4}}
\le\frac{W}{0.2999\cdot9\cdot10^{4}}\le\frac{W}{2999}.\qedhere
\]
\end{proof}

\begin{lemma}[Correction primes with weights]\label{lem:corr}
Assume GRH and \eqref{eq:hyp}. Let $k\ge1$ be an integer with $18k^{2}\varphi(k_0)\log X\le X$, and
let $\sim$ be a symmetric relation on $\cQ$ such that every element of $\cQ$ is related to at most two
others. Let $\cX'$ be the set of $\chi\in\cX$ whose conductor does not divide $k_0$, and for every
$\chi\in\cX'$ let $w_\chi:[0,1]\to[0,\infty)$ be a continuous function. Then there are distinct primes
$q_1,\dots,q_k\in\cQ$, no two of them related, such that
\begin{equation}\label{eq:corr}
\sum_{\chi\in\cX'}\int_0^1w_\chi(\theta)\prod_{j=1}^{k}\Bigl|\frac{1+\chi(q_j)\ph(\theta)}{2}\Bigr|\,d\theta
\ \le\ \frac32\,(0.71)^{k}\sum_{\chi\in\cX'}\int_0^1w_\chi(\theta)\,d\theta .
\end{equation}
\end{lemma}

The set $\cX'$ is finite by Lemma~\ref{lem:few}. With all $w_\chi$ concentrated at $\theta=0$ the
statement would be \cite[Lemma~4.2]{Mel}; the point here is that the bound holds after integration
against arbitrary weights, because the estimate for a single factor below is uniform in the phase.

\begin{proof}
By Lemma~\ref{lem:Qmean}(ii), $W>0$. Choose $q_1,\dots,q_k$ independently at random in $\cQ$, each with
the law $\Prob[q]:=w_1(q)/W$.

\emph{One factor.} For a complex number $z$ with $|z|\le1$,
$|\frac{1+z}2|^{2}=\frac14(1+2\re z+|z|^{2})\le\frac12(1+\re z)$. Let $\chi\in\cX'$ and $\theta$ real, and put
$M_\chi:=W^{-1}\sum_{q\in\cQ}w_1(q)\chi(q)$; by Lemma~\ref{lem:Qmean}(iv), $|M_\chi|\le1/2999$. Then
\[
\Ex\Bigl|\frac{1+\chi(q_j)\ph(\theta)}{2}\Bigr|^{2}\le\frac12+\frac12\re\bigl(\ph(\theta)M_\chi\bigr)
\le\frac12+\frac{1}{2\cdot2999}\le0.5002
\]
for every $\theta$: the phase $\ph(\theta)$ is the same for every $q$, so it comes out of the mean.

\emph{The product.} By independence, $\Ex\prod_j|\frac{1+\chi(q_j)\ph(\theta)}2|^{2}\le(0.5002)^{k}$, and by
the Cauchy--Schwarz inequality $\Ex\prod_j|\frac{1+\chi(q_j)\ph(\theta)}2|\le(0.5002)^{k/2}\le(0.71)^{k}$, as
$0.71^{2}=0.5041$.

\emph{The mean.} Let $Z\ge0$ be the left-hand side of \eqref{eq:corr}, a function of $(q_1,\dots,q_k)$.
The expectation is a finite sum over $\cQ^{k}$, so it commutes with the sum over $\chi$ and with the
integral, and $\Ex Z\le(0.71)^{k}S$, where $S$ is the sum on the right of \eqref{eq:corr} without the
factor $\frac32(0.71)^k$.

\emph{Bad tuples.} Call a tuple bad if two of its entries are equal or related. For $i\ne j$,
\[
\Prob[q_i=q_j\text{ or }q_i\sim q_j]=\sum_q\Prob[q_i=q]\,\Prob\bigl[q_j\in\{q\}\cup\{q':q'\sim q\}\bigr]
\le3\max_q\Prob[q],
\]
and by Lemma~\ref{lem:Qmean}(ii), (iii),
\[
\max_q\Prob[q]\le\frac{\log X}{W}\le\frac{\varphi(k_0)\log X}{0.2999\,X}.
\]
So
\[
\Prob[\text{bad}]\le\binom k2\cdot3\max_q\Prob[q]\le\frac32\,k^{2}\,\frac{\varphi(k_0)\log X}{0.2999\,X}
\le\frac{3/2}{18\cdot0.2999}<\frac13 .
\]

\emph{Conclusion.} $\Ex[Z\cdot\mathbf 1_{\text{not bad}}]\le\Ex Z\le(0.71)^{k}S$ and
$\Prob[\text{not bad}]\ge\frac23$, so some tuple that is not bad has $Z\le\frac32(0.71)^{k}S$.
\end{proof}

\section{Subset products with a prescribed number of factors}\label{sec:fourier}

The following proposition is the analogue of \cite[Theorem~4.3]{Mel} for the pair (class of the
product, number of factors). It uses no hypothesis on zeros of $L$-functions.

\begin{proposition}\label{prop:fourier}
Let
\begin{itemize}
\item $\cP$ be a finite non-empty set of primes, $N:=|\cP|$, and $\cP'\subseteq\cP$, $n':=|\cP'|$;
\item $k\ge0$ an integer and $q_1,\dots,q_k$ distinct primes, none of them in $\cP'$;
\item $L'\ge1$ an integer such that every prime in $\cP'\cup\{q_1,\dots,q_k\}$ is prime to $L'$, and
$D\ge L'$ a real number;
\item $\eta>0$ a real number, and $\cX$ the set of primitive Dirichlet characters $\chi$ of conductor at
most $D$ with $|\sum_{p\in\cP}\chi(p)|\ge\eta N$;
\item $m$ an integer with $1\le m<n'$ such that $\rho:=m/n'<\frac12$, and $R:=m+\lfloor k/2\rfloor$.
\end{itemize}
Let $\bB$ be a random subset of $\cP'$ containing each element independently with probability $\rho$,
and $\bI$ a random subset of $\{1,\dots,k\}$ containing each index independently with probability
$\frac12$, independent of $\bB$; put $n_{\bB,\bI}:=\prod_{p\in\bB}p\prod_{j\in\bI}q_j$. Put
$\Phi_\chi(\theta):=\prod_{p\in\cP}|1-\rho+\rho\chi(p)\ph(\theta)|$, let $\cX^{*}$ be the set of the
non-trivial $\chi\in\cX$ whose conductor divides $L'$, and
\[
\tau_1:=\sum_{\chi\in\cX^{*}}\int_0^1\Phi_\chi(\theta)\prod_{j=1}^{k}\Bigl|\frac{1+\chi(q_j)\ph(\theta)}2\Bigr|\,d\theta,
\]
\[
\Lambda:=\rho(1-\rho)\bigl(n'-\eta N-|\cP\setminus\cP'|\bigr).
\]
Then for every integer $g$ prime to $L'$,
\begin{multline*}
\Prob\bigl[n_{\bB,\bI}\equiv g\!\!\!\pmod{L'}\ \text{and}\ |\bB|+|\bI|=R\bigr]\\
\ge\ \frac{1}{\varphi(L')}\Bigl(\frac{3}{20(k+1)\sqrt m}-(1-2\rho)^{-|\cP\setminus\cP'|}\,\tau_1
-\varphi(L')\,\ee^{-\Lambda}\Bigr).
\end{multline*}
\end{proposition}

The probability is the finite sum of $\rho^{|B|}(1-\rho)^{n'-|B|}2^{-k}$ over the pairs $(B,I)$ with
$B\subseteq\cP'$, $I\subseteq\{1,\dots,k\}$, $n_{B,I}\equiv g\pmod{L'}$ and $|B|+|I|=R$.

\begin{proof}
Let $H:=(\Z/L'\Z)^{\times}$. Put $n:=n_{\bB,\bI}$, an element of $H$ since the primes used are prime to
$L'$, and $S:=|\bB|+|\bI|$. For integers $s$ we have $\mathbf 1[s=R]=\int_0^1\ph((s-R)\theta)\,d\theta$. With
the orthogonality of the characters $\vartheta$ of $H$ and independence,
\begin{equation}\label{eq:fourier}
\begin{aligned}
\Prob[n\equiv g\text{ and }S=R]&=\frac1{|H|}\sum_{\vartheta}\overline\vartheta(g)\int_0^1\ph(-R\theta)\,F(\vartheta,\theta)\,d\theta,\\
F(\vartheta,\theta)&:=\Ex\bigl[\vartheta(n)\ph(S\theta)\bigr]\\
&\phantom{:}=\prod_{p\in\cP'}\bigl(1-\rho+\rho\,\vartheta(p)\ph(\theta)\bigr)\prod_{j=1}^{k}\frac{1+\vartheta(q_j)\ph(\theta)}{2};
\end{aligned}
\end{equation}
for the second line note that $\vartheta(n)\ph(S\theta)=\prod_{p\in\bB}\vartheta(p)\ph(\theta)\prod_{j\in\bI}
\vartheta(q_j)\ph(\theta)$. For $\theta=0$ and without the condition on $S$ this is \cite[(4.8)]{Mel}. Write
$\chi_\vartheta$ for the primitive character inducing $\vartheta$; its conductor divides $L'$, so it is at
most $D$, and $\vartheta(r)=\chi_\vartheta(r)$ for $r\in\cP'\cup\{q_j\}$. We split the characters into three
classes.

\emph{(a) $\vartheta$ trivial.} Then $F(1,\theta)=\Ex\ph(S\theta)$, and the term of \eqref{eq:fourier} is
$\Prob[S=R]$. Since $R=m+\lfloor k/2\rfloor$ and $\bB$, $\bI$ are independent,
$\Prob[S=R]\ge\Prob[|\bB|=m]\,\Prob[|\bI|=\lfloor k/2\rfloor]$. By Lemma~\ref{lem:binom}(i) with $n=n'$ (here
$\rho=m/n'$ exactly and $1\le m<n'$) and Lemma~\ref{lem:binom}(ii),
$\Prob[S=R]\ge\frac{3}{20\sqrt m}\cdot\frac1{k+1}$.

\emph{(b) $\vartheta$ non-trivial and $\chi_\vartheta\notin\cX$.} Then $|\sum_{p\in\cP}\chi_\vartheta(p)|<\eta N$,
so for every $\theta$
\[
\sum_{p\in\cP'}\bigl(1-\re(\vartheta(p)\ph(\theta))\bigr)\ \ge\ n'-\Bigl|\sum_{p\in\cP'}\chi_\vartheta(p)\Bigr|
\ \ge\ n'-\eta N-|\cP\setminus\cP'| .
\]
For $|z|=1$ we have $|1-\rho+\rho z|^{2}=1-2\rho(1-\rho)(1-\re z)\le\exp(-2\rho(1-\rho)(1-\re z))$; the
numbers $\vartheta(p)\ph(\theta)$, $p\in\cP'$, have modulus $1$, and the factors
$|\frac12(1+\vartheta(q_j)\ph(\theta))|$ are at most $1$. So
$|F(\vartheta,\theta)|\le\exp(-\rho(1-\rho)\sum_{p\in\cP'}(1-\re(\vartheta(p)\ph(\theta))))\le\ee^{-\Lambda}$ for
every $\theta$ (also when $\Lambda<0$, since $|F|\le1$). There are at most $|H|=\varphi(L')$ such $\vartheta$,
and their total contribution to the sum in \eqref{eq:fourier} is at most $\varphi(L')\ee^{-\Lambda}$ in absolute
value.

\emph{(c) $\vartheta$ non-trivial and $\chi_\vartheta\in\cX$.} Then $\chi_\vartheta\in\cX^{*}$. Since
$|\chi_\vartheta(p)|\le1$, each factor $|1-\rho+\rho\chi_\vartheta(p)\ph(\theta)|$ with $p\in\cP\setminus\cP'$ is at
least $1-2\rho>0$, whence
\[
|F(\vartheta,\theta)|\ \le\ (1-2\rho)^{-|\cP\setminus\cP'|}\,\Phi_{\chi_\vartheta}(\theta)\prod_{j=1}^{k}
\Bigl|\frac{1+\chi_\vartheta(q_j)\ph(\theta)}{2}\Bigr| .
\]
As $\vartheta\mapsto\chi_\vartheta$ is injective and the terms of $\tau_1$ are non-negative, the total
contribution of these $\vartheta$ is at most $(1-2\rho)^{-|\cP\setminus\cP'|}\tau_1$ in absolute value.

Since $|\overline\vartheta(g)|=1$ and the term of class (a) is real and non-negative, \eqref{eq:fourier} gives
the inequality stated.
\end{proof}

\section{The count at one scale}\label{sec:scale}

Throughout this section the data are: integers $c\ge1$, $a\ne0$, $u\ne0$, $v\ne0$; an integer $M_0\ge1$
with $\gcd(M_0,uv)=1$; and real numbers $0<\alpha<\frac12$, $0<\eps<1$ and $0<\eta\le\alpha$. The constants $C_1$, $X_0$ are
those of Section~\ref{sec:quoted}. Here $\eta$ is the exponent of the upper end $x^{1-\eta}$ of the range of $R$. Section~\ref{ss:setting},
Lemma~\ref{lem:few} and Proposition~\ref{prop:fourier} have a parameter of the same name, the threshold of the
exceptional set; wherever they are applied below, that parameter is taken equal to $\frac13$, and it is written
$\frac13$.

\begin{definition}[The parameters at scale $x$]\label{def:param}
For a real $x>1$ put
\begin{itemize}
\item $\lambda:=\log x$, $y:=x^{\alpha}$, and $k_0:=$ the product of the primes dividing $uv$;
\item $\cA:=\{t\in(\Z/k_0\Z)^{\times}:\gcd(ct-a,k_0)=1\}$; so a prime $p\nmid k_0$ is admissible in the sense
of Section~\ref{ss:setting} if and only if $\gcd(cp-a,uv)=1$;
\item $\cP:=\{p\text{ prime}:\ \sqrt x<p\le x,\ \Pp(cp-a)\le x^{\alpha},\ \gcd(cp-a,uv)=1\}$ and
$N:=|\cP|=N_{c,a,|uv|}(x;\alpha)$;
\item $L:=\lcm\{cp-a:p\in\cP\}$ ($L:=1$ if $\cP$ is empty);
\item $K:=135x/(N\lambda)$ (here and below $N\ge1$; a scale with $N=0$ is not admissible), $K^{+}:=\max(K,1)$, and $k:=\lceil6\log(300K^{+})\rceil$;
\item $D:=M_0L(cx+|a|)^{k}$ and $n':=N-3k$.
\end{itemize}
\end{definition}

Here $K$ is the $K$ of Section~\ref{ss:setting} with $X=x$ and the threshold of that section equal to $\frac13$. (In \cite{Mel} the number of
correction primes is $\lceil3\log(12K)\rceil$; the larger $k$ pays for the factor $1/((k+1)\sqrt m)$ of the
main term below.)

\begin{definition}[Admissible scales]\label{def:adm}
Let $C_L\ge0$ be a real number. A real $x>1$ is \emph{admissible} (for the data and $C_L$) if the
following hold.
\begin{enumerate}[label=\textup{(T\arabic*)}]
\item $x\ge\max(X_0,16)$ and $\sqrt x\ge\max(c+|a|,k_0,M_0)$.
\item $\log L\le C_Ly$.
\item $N\ge27k$; $k\le\lambda$; $\log M_0+2k\lambda\le y$;
$9\cdot10^{4}C_1\varphi(k_0)\sqrt x\,\lambda^{2}\bigl(\log(3k_0)+(C_L+1)y\bigr)\le N$; and
$18k^{2}\varphi(k_0)\lambda\le x$.
\item $4x^{1-\eta}\le n'$; $12k\,x^{1-\eta}\le0.18\,n'$; $y\lambda\ge2k$; and $y\lambda\ge4$.
\item $\log(40(k+1))+(C_L+1)y+\frac12\log(y\lambda/2)\le y\lambda/8$.
\item $1/y+\log(x/n')/(\eta\lambda)+(C_L+2)/(\eta\lambda^{2})\le\eps$; and
$\log(10(k+1))+\lambda/2\le y$.
\end{enumerate}
\end{definition}

None of these conditions involves $R$.

\begin{lemma}[Large scales are admissible]\label{lem:eventually}
Suppose that $S(c,a,|uv|;\alpha)$ holds. Then there are $C_L\ge0$ and $x_0$ such that every real
$x\ge x_0$ is admissible for the data and $C_L$.
\end{lemma}

\begin{proof}
Put $\kappa:=\min\{\frac1{12},\frac12(\frac12-\alpha),\frac\eta2,\frac{\eta\eps}8\}$. By the supply
hypothesis there is $x(\kappa)$ with $N\ge x^{1-\kappa}$ for $x\ge x(\kappa)$. For such $x$ with $x\ge\ee$ put
$\eps(x):=1-(\log N)/\lambda$; then $N=x^{1-\eps(x)}$ and $0\le\eps(x)\le\kappa$, since $N\le x$. Hence
$K=135x^{\eps(x)}/\lambda\le135x^{\eps(x)}$ and $K^{+}\le135x^{\eps(x)}$, so
\begin{equation}\label{eq:kbound}
k\ \le\ 6\log(300\cdot135)+6\eps(x)\lambda+1\ \le\ 65+6\kappa\lambda\ \le\ 65+\lambda/2 .
\end{equation}
Let $C_\pi$ be an absolute constant with $\pi(t)\le C_\pi t/\log t$ for $t\ge2$ (Chebyshev's bound; see
\cite[Chapter~XXII]{HW}), and put $C_L:=2C_\pi/\alpha$. We check (T1)--(T6) for all large $x$.

(T1) is clear. (T2): when $\sqrt x\ge c+|a|$, every $p\in\cP$ has $cp-a>0$; every prime power $\ell^{j}$
dividing $L$ divides some $cp-a$ with $p\in\cP$, so $\ell\le\Pp(cp-a)\le y$ and $\ell^{j}\le cx+|a|$. Hence
$\log L\le\pi(y)\log(cx+|a|)$, and for $y\ge2$ and $x\ge c+|a|$ this is at most
$(C_\pi y/(\alpha\lambda))\cdot2\lambda=C_Ly$.

(T3): $N\ge x^{11/12}$, and $k=O(\lambda)$ by \eqref{eq:kbound}, so $N\ge27k$ for large $x$; $k\le\lambda$ once
$\lambda\ge130$; $\log M_0+2k\lambda\le\log M_0+2\lambda^{2}\le y$ for large $x$. The left-hand side of the
fourth condition is $O(x^{1/2+\alpha}\lambda^{2})$, while $N\ge x^{1-\kappa}$ and
$1-\kappa\ge\frac34+\frac\alpha2>\frac12+\alpha$. The fifth condition has left-hand side $O(\lambda^{3})$.

(T4): for large $x$ we have $N\ge6k$, hence $n'\ge N/2\ge\frac12x^{1-\kappa}$; then $4x^{1-\eta}\le n'$ as
soon as $x^{\eta-\kappa}\ge8$, which holds for large $x$ because $\kappa\le\eta/2$, and
$12kx^{1-\eta}\le0.18n'$ as soon as $x^{\eta-\kappa}\ge(12/0.09)(65+\lambda/2)$. Finally $y\ge2$ and
$k\le\lambda$ give $y\lambda\ge2k$, and $y\lambda\ge4$.

(T5): by \eqref{eq:kbound} the left-hand side is at most $\log(40(\lambda+66))+(C_L+1)y+\lambda$, which is less
than $y\lambda/8$ for large $x$.

(T6): $1/y\to0$ and $(C_L+2)/(\eta\lambda^{2})\to0$; and $x/n'\le2x/N=2x^{\eps(x)}$, so
$\log(x/n')/(\eta\lambda)\le\kappa/\eta+(\log2)/(\eta\lambda)\le\eps/8+(\log 2)/(\eta\lambda)$. So the
first condition holds for large $x$, and the second is clear by \eqref{eq:kbound}.
\end{proof}

The threshold $x_0$ depends on $c,a,u,v,M_0,\alpha,\eps,\eta$, on $X_0$, $C_1$, $C_\pi$ and on the function
$x(\kappa)$ of the supply; we do not compute it.

\begin{lemma}[Consequences of admissibility]\label{lem:conseq}
Let $x$ be admissible for the data and $C_L$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item every prime $r>\sqrt x$ satisfies $r>\max(c,|a|,k_0,M_0)$ and $r>y$; moreover
$cx+|a|\le(c+|a|)x\le x^{3/2}<(0.55x)^{2}$ and $\log(cx+|a|)\le2\lambda$;
\item $k\ge1$, $D\ge x$, and $\log D\le(C_L+1)y$;
\item hypothesis \eqref{eq:hyp} of Section~\ref{ss:setting} holds with $X=x$, the threshold of that section equal to $\frac13$, and the $k_0$,
$\cA$, $\cP$, $D$ of Definition~\ref{def:param};
\item $(k+1)\,K\,(0.71)^{k}\le1/100$;
\item for every real $t\ge y\lambda/2$, $40(k+1)D\sqrt t\,\ee^{-t/4}\le1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $r>\sqrt x\ge c+|a|>\max(c,|a|)$, and $r>\sqrt x\ge\max(k_0,M_0)$; $y=x^{\alpha}<\sqrt x$ as
$\alpha<\frac12$. Next $cx+|a|\le(c+|a|)x\le x^{3/2}$ by (T1), and $x^{3/2}<0.3025x^{2}$ because $x\ge16$
(the threshold is $(1/0.3025)^{2}<11$); so $\log(cx+|a|)\le\frac32\lambda$.

(b) $k\ge\lceil6\log300\rceil=35$. By (T3) $\cP$ is not empty, so $L$ is a positive integer, and
$D\ge cx+|a|\ge x$. By (T2), (a) and (T3), $\log D=\log M_0+\log L+k\log(cx+|a|)\le\log M_0+C_Ly+2k\lambda
\le(C_L+1)y$.

(c) By (a) every $p\in\cP$ satisfies $p\nmid k_0$, and $\gcd(cp-a,k_0)=1$, so $p$ is admissible; $\cP$ is a set
of $N$ admissible primes in $(\sqrt x,x]$; $x\ge X_0$; $D\ge x$. With $E=\sqrt x\lambda^{2}\log(3Dk_0)\le
\sqrt x\lambda^{2}(\log(3k_0)+(C_L+1)y)$ by (b), condition (T3) gives $10^{4}C_1\varphi(k_0)E\le N/9=(\frac13)^{2}N$.

(d) The function $k\mapsto(k+1)(0.71)^{k/2}$ on the integers $k\ge0$ has its maximum $2.548\ldots$ at $k=5$, so
it is at most $3$; and $(0.71)^{1/2}=0.8426\ldots\le\ee^{-1/6}=0.8464\ldots$. Since $k\ge6\log(300K^{+})$,
\[
(k+1)(0.71)^{k}=(k+1)(0.71)^{k/2}\cdot(0.71)^{k/2}\le3\,\ee^{-k/6}\le\frac{3}{300K^{+}}\le\frac1{100K}.
\]
(e) The function $t\mapsto\sqrt t\,\ee^{-t/4}$ is non-increasing for $t\ge2$, and $y\lambda/2\ge2$ by (T4). At
$t=y\lambda/2$ the logarithm of the left-hand side is at most
$\log(40(k+1))+(C_L+1)y+\frac12\log(y\lambda/2)-y\lambda/8\le0$, by (b) and (T5).
\end{proof}

\begin{theorem}[The core of Theorem~\ref{thm:scale}]\label{thm:core}
Assume GRH. Let $C_L\ge0$, let $x$ be admissible for the data and $C_L$, and let $R$ be an integer with
$x^{\alpha}\log x\le R\le x^{1-\eta}$. Then $|\cN_R(x;c,a,u,v,M_0)|\ge\exp((1-\eps)R\log(x/R))$.
\end{theorem}

\begin{proof}
Write $\lambda=\log x$, $y=x^{\alpha}$, and let the parameters be those of Definition~\ref{def:param}.

\emph{Step 1: the supply.} By Lemma~\ref{lem:conseq}(a) every $p\in\cP$ satisfies $p\nmid k_0$ and $cp-a>0$, and
it is admissible. By (T3), $N\ge27$, so $\cP$ and $\cA$ are not empty. Every prime factor of $L$ is at
most $y$.

\emph{Step 2: the setting.} We apply Section~\ref{ss:setting} with $X=x$, its threshold equal to $\frac13$, and the $k_0$, $\cA$,
$\cP$, $D$ of Definition~\ref{def:param}; then $K$ is the $K$ of the setting, and \eqref{eq:hyp} holds by
Lemma~\ref{lem:conseq}(c). Let $\cQ$ be the set of all admissible primes in $(0.55x,0.95x)$ and $\cX$ the
exceptional set. By Lemma~\ref{lem:few}, $|\cX|\le K$, and by (T3), $18k^{2}\varphi(k_0)\log x\le x$. On
$\cQ$ define $q\sim q'$ if $q\ne q'$ and ($q'\mid cq-a$ or $q\mid cq'-a$). This relation is symmetric, and
every $q\in\cQ$ is related to at most two others: $0<cq-a<(0.55x)^{2}$ by Lemma~\ref{lem:conseq}(a), so
$cq-a$ has at most one prime factor above $0.55x$; and the primes $q'\in(0.55x,0.95x)$ with $q\mid cq'-a$ lie in
one residue class modulo $q$ (as $q>c$, $c$ is invertible modulo $q$) and in an interval of length
$0.4x<q$, so there is at most one of them.

\emph{Step 3: the number of factors, and the weights.} Put
\[
m:=R-\lfloor k/2\rfloor,\qquad \rho:=m/n' .
\]
By (T4), $R\ge y\lambda\ge2k$, so $m\ge\frac34R\ge y\lambda/2\ge2$; and $m\le R\le x^{1-\eta}\le n'/4$.
Hence $1\le m<n'$, $0<\rho\le\frac14$, and $12k\rho\le12kx^{1-\eta}/n'\le0.18$. For $\chi\in\cX$ put
\[
\Phi_\chi(\theta):=\prod_{p\in\cP}\bigl|1-\rho+\rho\chi(p)\ph(\theta)\bigr| ,
\]
a continuous function with values in $[0,1]$; it depends on $\cP$, $\rho$ and $\chi$ only, and in particular
it is defined before the correction primes are chosen. By Lemma~\ref{lem:mean} with the $N$ numbers
$z_p=\chi(p)$ (some of which may vanish) and $\rho(1-\rho)N\ge\rho\cdot\frac34\cdot n'=\frac34m$,
\begin{equation}\label{eq:phibound}
\int_0^1\Phi_\chi(\theta)\,d\theta\ \le\ \Bigl(\frac{\pi}{8\rho(1-\rho)N}\Bigr)^{1/2}\ \le\ \Bigl(\frac{\pi}{6m}\Bigr)^{1/2}.
\end{equation}

\emph{Step 4: the correction primes, chosen for this $R$.} Let $\cX'$ be the set of $\chi\in\cX$ whose
conductor does not divide $k_0$. Lemma~\ref{lem:corr} with the weights $w_\chi:=\Phi_\chi$, together with
\eqref{eq:phibound} and $|\cX'|\le|\cX|\le K$, gives distinct primes $q_1,\dots,q_k\in\cQ$, no two of them
related, with
\begin{equation}\label{eq:corrR}
\sum_{\chi\in\cX'}\int_0^1\Phi_\chi(\theta)\prod_{j=1}^{k}\Bigl|\frac{1+\chi(q_j)\ph(\theta)}{2}\Bigr|\,d\theta
\ \le\ \frac32\,(0.71)^{k}K\Bigl(\frac{\pi}{6m}\Bigr)^{1/2}.
\end{equation}
They depend on $R$, through $\rho$. Put
\begin{gather*}
L':=\lcm\bigl(M_0,\,L,\,cq_1-a,\dots,cq_k-a\bigr),\\
\cP'':=\{p\in\cP:\ p\notin\{q_1,\dots,q_k\},\ p\nmid cq_j-a\text{ for all }j\}.
\end{gather*}
Then $1\le L'\le M_0L(cx+|a|)^{k}=D$. For each $j$, at most three primes of $\cP$ are equal to $q_j$ or divide
$cq_j-a$, because $0<cq_j-a<x^{3/2}$ has at most two prime factors above $\sqrt x$. So $|\cP''|\ge N-3k=n'$. Let
$\cP'$ be a subset of $\cP''$ with exactly $n'$ elements; then $|\cP\setminus\cP'|=3k$. (In \cite{Mel} the set
$\cP''$ itself is used; the trimming makes $\rho=m/|\cP'|$ independent of the correction primes, which were
chosen after $\rho$.)

\emph{Step 5: arithmetic.} (a) Every $r\in\cP'\cup\{q_1,\dots,q_k\}$ is prime to $L'$. Indeed $r>\sqrt x$, so
$r\nmid M_0$ and $r\nmid L$ by Lemma~\ref{lem:conseq}(a) and Step~1. For $r\in\cP'$, $r\nmid cq_j-a$ by the
definition of $\cP''$; for $r=q_i$ with $i\ne j$, $q_i\nmid cq_j-a$ because $q_i\ne q_j$ and $q_i\not\sim q_j$;
and $q_j\nmid cq_j-a$ because $q_j\nmid a$, as $q_j>|a|\ge1$.

(b) $\gcd(L',uv)=1$: $M_0$ is prime to $uv$ by hypothesis, $cp-a$ is prime to $uv$ for $p\in\cP$, and $cq_j-a$
is prime to $uv$ because $q_j$ is admissible. Hence $\gcd(L',k_0)=1$, and $u$, $v$ are units modulo $L'$. Fix
an integer $g$ with $vg\equiv u\pmod{L'}$; it is prime to $L'$.

(c) For $B\subseteq\cP'$ and $I\subseteq\{1,\dots,k\}$ put $n_{B,I}:=\prod_{p\in B}p\prod_{j\in I}q_j$. Since
$\cP'\cap\{q_1,\dots,q_k\}=\emptyset$ and the $q_j$ are distinct, $n_{B,I}$ is squarefree with
$\omega(n_{B,I})=|B|+|I|$, and $(B,I)\mapsto n_{B,I}$ is injective. Every prime factor $r$ of $n_{B,I}$ lies in
$(\sqrt x,x]$ and satisfies $\gcd(cr-a,uv)=1$. If $n_{B,I}\equiv g\pmod{L'}$, then $v\,n_{B,I}\equiv u\pmod{L'}$,
and $L'$ is a multiple of $M_0$ and of $cr-a=|cr-a|$ for every prime factor $r$ of $n_{B,I}$. So
\begin{equation}\label{eq:inN}
|B|+|I|=R\ \text{ and }\ n_{B,I}\equiv g\!\!\!\pmod{L'}\quad\Longrightarrow\quad n_{B,I}\in\cN_R(x).
\end{equation}

\emph{Step 6: Fourier analysis.} Apply Proposition~\ref{prop:fourier} to $\cP$, $\cP'$, $q_1,\dots,q_k$, $L'$,
$D$, its parameter $\eta$ equal to $\frac13$, and $m$; its hypotheses hold by Steps~3--5, and its $\cX$ is the exceptional set of
Step~2. In its notation:
\begin{itemize}
\item A non-trivial primitive character whose conductor divides $L'$ has a conductor greater than $1$ and prime
to $k_0$, by Step~5(b), so its conductor does not divide $k_0$. Hence $\cX^{*}\subseteq\cX'$, and since the
terms of \eqref{eq:corrR} are non-negative, $\tau_1$ is at most the left-hand side of \eqref{eq:corrR}. By
\eqref{eq:corrR} and Lemma~\ref{lem:conseq}(d),
\[
\tau_1\ \le\ \frac32(0.71)^{k}K\Bigl(\frac{\pi}{6m}\Bigr)^{1/2}\ \le\ \frac{\frac32(\pi/6)^{1/2}}{100(k+1)\sqrt m}.
\]
\item $|\cP\setminus\cP'|=3k$, and $-\log(1-t)\le2t$ for $0\le t\le\frac12$, so
$(1-2\rho)^{-3k}\le\exp(12k\rho)\le\exp(0.18)\le1.2$ by Step~3. Hence, as
$1.2\cdot1.5\cdot(\pi/6)^{1/2}/100=0.0130\ldots\le\frac1{40}$,
\[
(1-2\rho)^{-|\cP\setminus\cP'|}\,\tau_1\ \le\ \frac{1}{40(k+1)\sqrt m}.
\]
\item $\Lambda=\rho(1-\rho)(n'-N/3-3k)$. The inequality $N\ge27k$ of (T3) is equivalent to
$n'-N/3-3k\ge n'/2$, so $\Lambda\ge\rho(1-\rho)n'/2=(1-\rho)m/2\ge\frac38m\ge\frac m4$. As
$\varphi(L')\le L'\le D$ and $m\ge y\lambda/2$, Lemma~\ref{lem:conseq}(e) with $t=m$ gives
$\varphi(L')\ee^{-\Lambda}\le D\ee^{-m/4}\le1/(40(k+1)\sqrt m)$.
\end{itemize}
Therefore, with $H:=(\Z/L'\Z)^{\times}$,
\begin{multline}\label{eq:prob}
\Prob\bigl[n_{\bB,\bI}\equiv g\!\!\!\pmod{L'}\ \text{and}\ |\bB|+|\bI|=R\bigr]\\
\ge\ \frac{1}{|H|}\cdot\frac{\frac3{20}-\frac1{40}-\frac1{40}}{(k+1)\sqrt m}=\frac{1}{10\,|H|\,(k+1)\sqrt m}.
\end{multline}

\emph{Step 7: the count.} A pair $(B,I)$ with $|B|+|I|=R$ has $|B|\ge R-k\ge0$, and its probability is
$\rho^{|B|}(1-\rho)^{n'-|B|}2^{-k}\le\rho^{R-k}2^{-k}$. So by \eqref{eq:prob} the number of pairs $(B,I)$ with
$|B|+|I|=R$ and $n_{B,I}\equiv g\pmod{L'}$ is at least
\[
\frac{2^{k}\rho^{-(R-k)}}{10\,|H|\,(k+1)\sqrt m}\ \ge\ \frac{(n'/R)^{R-k}}{10D(k+1)\sqrt R},
\]
using $\rho^{-1}=n'/m\ge n'/R\ge1$, $2^{k}\ge1$, $|H|\le D$ and $m\le R$. By \eqref{eq:inN} and the injectivity
of Step~5(c), $|\cN_R(x)|$ is at least this number, whose logarithm is
$(R-k)\log(n'/R)-\log(10D(k+1)\sqrt R)$. Now:
\begin{itemize}
\item $\log(x/R)\ge\eta\lambda$, since $R\le x^{1-\eta}$, and $\log(x/n')\ge0$; so
$\log(n'/R)=\log(x/R)-\log(x/n')\ge\log(x/R)\bigl(1-\log(x/n')/(\eta\lambda)\bigr)$;
\item $R-k\ge R(1-1/y)$, because $k\le\lambda\le R/y$ by (T3) and $R\ge y\lambda$;
\item by Lemma~\ref{lem:conseq}(b), $R\le x$, (T6), and $R\log(x/R)\ge y\lambda\cdot\eta\lambda$,
\begin{align*}
\log(10D(k+1)\sqrt R)&\le\log(10(k+1))+(C_L+1)y+\tfrac{\lambda}2\\
&\le(C_L+2)y\ \le\ \frac{C_L+2}{\eta\lambda^{2}}\,R\log(x/R).
\end{align*}
\end{itemize}
Since $\log(n'/R)\ge\log4>0$ and the factors are positive,
\begin{align*}
\log|\cN_R(x)|&\ \ge\ R\log(x/R)\Bigl[\Bigl(1-\frac1y\Bigr)\Bigl(1-\frac{\log(x/n')}{\eta\lambda}\Bigr)-\frac{C_L+2}{\eta\lambda^{2}}\Bigr]\\
&\ \ge\ (1-\eps)\,R\log(x/R),
\end{align*}
by $(1-s)(1-t)\ge1-s-t$ and (T6).
\end{proof}

\begin{remark}[The order of the choices]\label{rem:order}
The scale $x$ determines $\cP$, $L$, $K$, $k$, $D$ and the exceptional set $\cX$; then $R$ determines $m$ and
$\rho$, hence the weights $\Phi_\chi$; the weights determine the correction primes; and these determine $L'$,
$\cP'$ and $g$. The phase $\ph(\theta)$ is the same number for every prime, so the exceptional set does not see
it, and the mean of a correction factor is bounded uniformly in $\theta$ (Lemma~\ref{lem:corr}). The two new
analytic inputs are Lemma~\ref{lem:mean}, which bounds what an exceptional character can do to the distribution
of the size by what the trivial character does, and Lemma~\ref{lem:binom}, the lower bound for the main term.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:scale}]
If $\eps\ge1$, the bound with $\eps=\frac12$ gives $|\cN_R(x)|\ge1\ge\exp((1-\eps)R\log(x/R))$, as
$\log(x/R)\ge0$ in the range. We may assume $\eta\le\alpha$, since for $\eta>\alpha$ the range is contained in
the range for $\eta=\alpha$. Let $0<\eps<1$. By Lemma~\ref{lem:eventually}, for the data, $\eps$ and $\eta$,
there are $C_L\ge0$ and $x_0$
such that every $x\ge x_0$ is admissible for the data and $C_L$, and Theorem~\ref{thm:core} applies.
\end{proof}

\section{Proofs of Corollary~\ref{cor:large} and Theorems~\ref{thm:ab}, \ref{thm:factor}}\label{sec:proofs}

\begin{proof}[Proof of Corollary~\ref{cor:large}]
Since $R^{tR}$ is non-decreasing in $t$ for $R\ge1$, we may assume $0<\eps<1$. The function
$t\mapsto t^{\alpha}\log t$ is continuous and strictly increasing on $[1,\infty)$, from $0$ to $\infty$; for an
integer $R\ge1$ let $x=x(R)>1$ be the real number with $x^{\alpha}\log x=R$. Then $x(R)\to\infty$ as
$R\to\infty$, since $R\le x^{1+\alpha}$. Let $x_0$ be the threshold of Theorem~\ref{thm:scale} for the data,
$\eps':=\alpha\eps/2$ and $\eta:=\alpha$. Choose $R_0\ge3$ so large that for every $R\ge R_0$: $x(R)\ge\max(x_0,B_0^{2},\ee)$;
$x(R)^{\alpha}\log x(R)\le x(R)^{1-\alpha}$, which holds for large $x$ because $\alpha<\frac12$; and
\[
\frac{\log\log R+\log(1/\alpha)}{\alpha}\ \le\ \frac\eps2\log R .
\]
Let $R\ge R_0$, $x=x(R)$ and $\lambda=\log x$. Theorem~\ref{thm:scale} gives at least
$\exp((1-\eps')R\log(x/R))$ elements of $\cN_R(x)$. Each of them is squarefree with $\omega(n)=R$, all its prime
factors exceed $\sqrt x\ge B_0$, it satisfies the two other conditions, and $n\le x^{R}$; since $\lambda\ge1$,
$x^{\alpha}\le R$, so $x\le R^{1/\alpha}$ and $n\le R^{R/\alpha}$. Next, $\alpha\lambda+\log\lambda=\log R$ and
$\log\lambda\ge0$ give $\lambda\le(\log R)/\alpha$, hence $\log\lambda\le\log\log R+\log(1/\alpha)$ and
$\alpha\lambda\ge\log R-\log\log R-\log(1/\alpha)$. So
\begin{align*}
\log(x/R)&=(1-\alpha)\lambda-\log\lambda\\
&\ge\frac{1-\alpha}{\alpha}\bigl(\log R-\log\log R-\log(1/\alpha)\bigr)-\log\log R-\log(1/\alpha)\\
&=\Bigl(\frac1\alpha-1\Bigr)\log R-\frac{\log\log R+\log(1/\alpha)}{\alpha}\ \ge\ \Bigl(\frac1\alpha-1-\frac\eps2\Bigr)\log R .
\end{align*}
Here $A:=\frac1\alpha-1-\frac\eps2>0$ and $A\le\frac1\alpha$, so $(1-\eps')A\ge A-\eps'/\alpha=\frac1\alpha-1-\eps$,
and the number of integers counted is at least $\exp((1-\eps')R\log(x/R))\ge R^{(1/\alpha-1-\eps)R}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ab}]
(i) Apply Corollary~\ref{cor:large} with $c=1$, $u=b$, $v=1$, $M_0=1$ and $B_0=2|ab|$, and take $R_0\ge2$. Let
$n$ be one of the integers it gives. It is squarefree with $R\ge2$ prime factors, so it is composite and
$n>1$; its prime factors exceed $2|ab|$, so $\gcd(n,2ab)=1$, and $n>|b|$, so $n\ne b$; and
$|p-a|=\lcm(1,|p-a|)$ divides $n-b$ for every prime $p\mid n$. So $n$ is an $(a,b)$-Carmichael number
counted by $C_{a,b}(R^{R/\alpha};R)$.

(ii) If $a$ is even or $b$ is odd, $S(1,a,|b|;\alpha)$ holds for $\bzero<\alpha<\frac12$ by
Lemma~\ref{lem:supply}(b) with $e=|b|$, and (i) applies. For the last assertion take, for instance,
$\alpha=0.45$ and $\eps=\frac12$: then $C_{a,b}(R^{R/\alpha};R)\ge1$ for $R\ge R_0$.

(iii) By Lemma~\ref{lem:supply}(a) with $e=|b|$, $S(1,a,|b|;\alpha)$ holds for $\alpha=0.2961$, and for every
$\alpha>15/(32\sqrt\ee)$ if $a>0$; apply (i).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:factor}]
This follows the proof of \cite[Theorem~1.7]{Mel}. Put $M_0:=\lcm\{|\ell-a|:\ell\mid m_0\text{ prime}\}$, and
$M_0:=1$ if $m_0=1$. No prime factor $\ell$ of $m_0$ equals $a$, since then $\gcd(\ell-a,bm_0)=|b|m_0\ge2$; so
$M_0\ge1$, and $\gcd(M_0,bm_0)=1$. Since $a$ is even or $b$ is odd, and $m_0$ is odd, $a$ is even or $|b|m_0$ is
odd, so $S(1,a,|b|m_0;\alpha)$ holds by Lemma~\ref{lem:supply}(b). Apply Corollary~\ref{cor:large} with $c=1$,
$u=b$, $v=m_0$, this $M_0$ and $B_0=2|ab|m_0$, and take $R_0\ge2$. For an integer $n_1$ given by it put
$n:=m_0n_1$. The prime factors of $n_1$ exceed $m_0$, so $n$ is squarefree with $\omega(m_0)+R$ prime factors;
it is composite, prime to $b$ (the prime factors of $n_1$ exceed $|b|$), and $n>|b|$, so $n\ne b$; and
$n\le m_0R^{R/\alpha}$. For a prime $p\mid n_1$, $p-a$ divides $m_0n_1-b=n-b$. For a prime $\ell\mid m_0$,
$\ell-a$ divides $M_0$, which divides $m_0n_1-b$. So $n$ is an $(a,b)$-Carmichael number with the stated
properties, and distinct $n_1$ give distinct $n$.
\end{proof}

\begin{remark}[Other applications]\label{rem:other}
The proofs of \cite[Theorem~1.9]{Mel} (rational Korselt bases) and \cite[Proposition~7.1(ii)]{Mel} (primes
dividing $a$) apply \cite[Proposition~5.1]{Mel} in the same way as the proofs above. We have not written out
the versions of these statements with a prescribed number of prime factors, and we make no claim about
them.
\end{remark}

\section{The whole range of \texorpdfstring{$R$}{R}}\label{sec:range}

\begin{proof}[Proof of Theorem~\ref{thm:range}]
We have $\eps\le1-\alpha-\eta<1$. Let $x_0$ be the threshold of Theorem~\ref{thm:scale} for the data, $\eps$ and $\eta$.
Choose $X_1$ so large that for $X\ge X_1$: $\log X\ge x_0$, $\log\log X\ge1$, and
$(\log\log X)^{2}\le\alpha^{2}(\log X)^{\eps/(\alpha+\eps)}$. Let $X\ge X_1$ and $R$ be as stated, and put
$\delta:=R\log\log X/\log X\in[\alpha+\eps,1-\eta]$ and
\[
z:=X^{1/R}=(\log X)^{1/\delta} .
\]
Since $\delta<1$, $z\ge\log X\ge x_0$. We check that $R$ lies in the range of Theorem~\ref{thm:scale} at the
scale $z$. \emph{Upper end:} $z^{1-\eta}=(\log X)^{(1-\eta)/\delta}\ge\log X\ge R$, because
$\delta\le1-\eta$ and $R=\delta\log X/\log\log X\le\log X$. \emph{Lower end:}
\[
z^{\alpha}\log z=(\log X)^{\alpha/\delta}\,\frac{\log\log X}{\delta}\ \le\ (\log X)^{\alpha/(\alpha+\eps)}\,\frac{\log\log X}{\alpha},
\]
while $R\ge\alpha\log X/\log\log X$; so $z^{\alpha}\log z\le R$ because
$(\log\log X)^{2}\le\alpha^{2}(\log X)^{1-\alpha/(\alpha+\eps)}$. Theorem~\ref{thm:scale} gives
$|\cN_R(z)|\ge\exp((1-\eps)R\log(z/R))$. Every $n\in\cN_R(z)$ is squarefree with $\omega(n)=R$, satisfies the
conditions of Theorem~\ref{thm:range}, and $n\le z^{R}=X$. Finally $\log R\le\log\log X$, so
$\log(z/R)=(\log\log X)/\delta-\log R\ge(1/\delta-1)\log\log X$, and
$R\log(z/R)\ge(1-\delta)R\log\log X/\delta=(1-\delta)\log X$. Hence the count is at least
$X^{(1-\eps)(1-\delta)}\ge X^{1-\delta-\eps}$.
\end{proof}

The proof uses Theorem~\ref{thm:scale} for $R$ anywhere in its range at the scale $z$, which is why the
uniformity in $R$ of that theorem matters.

For the upper bound in Corollary~\ref{cor:2b} we use, besides \cite[Theorem~6]{GP}, the following elementary
bound for all integers, proved here for completeness; for Carmichael numbers a bound of this strength
is \cite[Theorem~6]{GP}.

\begin{lemma}[Integers with many prime factors]\label{lem:upper}
For every real $X\ge3$ and every integer $R\ge1$,
\[
\#\{n\le X:\ \omega(n)\ge R\}\ \le\ \frac{X}{R!}\Bigl(\sum_{p\le X}\frac1p\Bigr)^{R}.
\]
Consequently, if $I$ is a compact subset of $(0,1]$, then
$\#\{n\le X:\omega(n)\ge R\}\le X^{1-\delta+o(1)}$ as $X\to\infty$, uniformly for the integers $R$ with
$\delta:=R\log\log X/\log X\in I$.
\end{lemma}

Here $\omega(n)$ is the number of distinct prime factors of $n$.

\begin{proof}
For each $n\le X$ with $\omega(n)\ge R$ there are at least $R!$ ordered $R$-tuples $(p_1,\dots,p_R)$ of
distinct primes, all at most $X$, with $p_1\cdots p_R\mid n$. Given such a tuple, at most $X/(p_1\cdots p_R)$
integers $n\le X$ are divisible by $p_1\cdots p_R$. Summing over all tuples,
\[
R!\,\#\{n\le X:\omega(n)\ge R\}\ \le\ X\sum_{p_1,\dots,p_R\le X}\frac{1}{p_1\cdots p_R}\ \le\ X\Bigl(\sum_{p\le X}\frac1p\Bigr)^{R}.
\]

For the second statement, Mertens' theorem \cite[Chapter~XXII]{HW} gives an absolute $C_0$ with
$\sum_{p\le X}1/p\le\log\log X+C_0$ for $X\ge3$, and $R!\ge(R/\ee)^{R}$. Write $\Lambda_2:=\log\log X$, so that
$R=\delta\log X/\Lambda_2$ and $\log R=\log\delta+\Lambda_2-\log\Lambda_2$. Then
\begin{align*}
\log\#\{n\le X:\omega(n)\ge R\}&\le\log X-R\bigl(\log R-1-\log(\Lambda_2+C_0)\bigr)\\
&=(1-\delta)\log X+\frac{\delta\log X}{\Lambda_2}\,\Theta,
\end{align*}
where $\Theta:=\log\Lambda_2+\log(\Lambda_2+C_0)+1-\log\delta$,
and the last term is $o(\log X)$ uniformly for $\delta\in I$, because $\delta$ and $-\log\delta$ are bounded on $I$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:2b}]
Put $\alpha_0:=15/(32\sqrt\ee)$, and let $\delta_-:=\min I$ and $\delta_+:=\max I$, so that
$\alpha_0<\delta_-\le\delta_+<1$. Choose $\alpha$ with $\alpha_0<\alpha<\min(\delta_-,\frac12)$ and put
$\eta:=1-\delta_+>0$; then $\alpha<\frac12$, and $S(1,1,1;\alpha)$ holds by Lemma~\ref{lem:supply}(a) with $a=e=1$.

\emph{Lower bound.} Let $0<\eps\le\delta_--\alpha$; then $\alpha+\eps\le\delta_-\le\delta_+=1-\eta$. Apply
Theorem~\ref{thm:range} with $c=a=u=v=M_0=1$ and this $\eta$. For $X\ge X_1$ and every integer $k$ with $\delta_k(X)\in I$, $k$
lies in the range of that theorem, and it gives at least $X^{1-\delta_k(X)-\eps}$ squarefree integers $n\le X$
with $\omega(n)=k$ and $p-1\mid n-1$ for every prime $p\mid n$. For $X$ large, $k\ge2$, so these integers are
composite, and by Korselt's criterion they are Carmichael numbers with exactly $k$ prime factors. So
$\log C_k(X)/\log X\ge1-\delta_k(X)-\eps$ for $X\ge X_1(\eps)$, uniformly for $\delta_k(X)\in I$; and $\eps$ may
be taken arbitrarily small.

\emph{Upper bound.} $C_k(X)\le\#\{n\le X:\omega(n)\ge k\}$, and Lemma~\ref{lem:upper} applies, since
$I\subset(0,1]$. Alternatively, \cite[Theorem~6]{GP} gives $C_k(X)\le X\ee^{O(y)}/k!$ for $3\le k\le y$, with
$y=\log X/\log\log X$, which is $X^{1-\delta_k(X)+o(1)}$ uniformly for $\delta_k(X)\in I$.
\end{proof}

\begin{remark}[The ends of the range]\label{rem:ends}
The range of $\delta$ in Corollary~\ref{cor:2b} is the union, over the exponents $\alpha>15/(32\sqrt\ee)$
for which Lichtman's supply is available and over $\eta>0$, of the intervals $(\alpha,1-\eta]$ on which
Theorem~\ref{thm:range} gives the lower bound; its two ends are $\alpha_0$ and $1$, and neither is reached.
What this paper leaves open of the lower half of Conjecture~2b is therefore $\delta\le\alpha_0$ and $\delta=1$. The end
$\delta=1$ is out of reach of the argument: at the scale $z=X^{1/R}$ of the proof of Theorem~\ref{thm:range},
the bound $R\le z^{1-\eta}$ of Theorem~\ref{thm:scale} fails for a fixed $\delta>1-\eta$ and large $X$.

If $S(1,1,1;\alpha)$ held for every $\alpha>0$, Theorem~\ref{thm:range} would give, under GRH, the lower bound of
Conjecture~2b for every compact subset of $(0,1)$, that is, for every $0<\delta<1$. A supply $S(1,1,1;\alpha)$ at every
$\alpha>0$ is stated, or follows at once from what is stated, in the unrefereed preprint from which \cite{GC} take
their supply (see \cite[Remark~6.6(1)]{Mel}); a supply $S(1,a,1;\alpha)$ at every $\alpha>0$ and every shift $a$,
\cite[Remark~6.6(4)]{Mel} states, can be deduced from Theorem~3 of an
unrefereed preprint of Hughes \cite{Hug}, by an argument of the author that is not written out there and has not
been refereed. Neither is used here, and no statement of this paper depends on them (the formal proofs of
Theorem~\ref{thm:ab}(iii) and of Corollary~\ref{cor:2b} do; Section~\ref{sec:formal}).

For other pairs $(a,b)$, Theorem~\ref{thm:range} with $c=1$, $u=b$, $v=1$, $M_0=1$ and
Lemma~\ref{lem:supply} give, under GRH, the lower bound $X^{1-\delta-\eps}$ for the integers counted there,
uniformly for $\delta$ in a compact subset of $(0.2961,1)$ when every prime factor of $b$ divides $a$, and
in a compact subset of $(\bzero,1)$ when $a$ is even or $b$ is odd.
\end{remark}

\section{Existence at the far end, the least number, and extremal Carmichael numbers}\label{sec:far}

\subsection{Proof of Theorem~\ref{thm:far}}

The data are those of Section~\ref{sec:scale}, without $\eps$ and $\eta$. Call a real $x>1$ \emph{weakly
admissible} (for the data and $C_L$) if (T1), (T2), (T3), (T5) and the last two clauses of (T4),
$y\lambda\ge2k$ and $y\lambda\ge4$, hold; that is, (T6) and the first two clauses of (T4), which are the
conditions that involve $\eps$ and $\eta$, are dropped. The proof of Lemma~\ref{lem:conseq} uses only (T1)--(T3),
the clause $y\lambda\ge4$ of (T4) and (T5), so Lemma~\ref{lem:conseq} holds for weakly admissible $x$.

\begin{lemma}[Weakly admissible scales]\label{lem:weak}
Suppose that $S(c,a,|uv|;\alpha)$ holds. There are $C_L\ge0$ and $x_1$ such that every real $x\ge x_1$ is
weakly admissible for the data and $C_L$, and satisfies $x^{\alpha}\log x\le0.015\,n'/k$.
\end{lemma}

\begin{proof}
Follow the proof of Lemma~\ref{lem:eventually} with $\kappa:=\min\{\frac1{12},\frac12(\frac12-\alpha),\frac\alpha2\}$
and $C_L:=2C_\pi/\alpha$. The verifications of (T1)--(T3), (T5) and of the last two clauses of (T4) use of
$\kappa$ only that $\kappa\le\frac1{12}$ and $\kappa\le\frac12(\frac12-\alpha)$, and do not involve $\eps$ or $\eta$.
Moreover, for large $x$, $n'\ge\frac12x^{1-\kappa}$ and $k\le\lambda$ by (T3), and
$1-\kappa\ge\frac{11}{12}>\alpha$, so $x^{\alpha}\lambda\le0.015\,n'/k$ for large $x$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:far}]
Let $C_L$ and $x_1$ be those of Lemma~\ref{lem:weak}, and take $x_0:=x_1$. Let $x\ge x_0$ and let $R$ be an
integer with $x^{\alpha}\log x\le R\le0.015\,n'/k$. We follow the proof of Theorem~\ref{thm:core}; the
upper end of the range of $R$ enters it only in Step~3, in Step~6 through Step~3, and in the second half of
Step~7. The changes are the following.

\emph{Steps 1, 2, 4, 5.} They do not use the upper end of the range, and are unchanged (in Step~4 the weights
and the correction primes depend on $R$ through $\rho$, as before).

\emph{Step 3.} We still have $R\ge y\lambda\ge2k$, so $m\ge\frac34R\ge y\lambda/2\ge2$. We replace
``$m\le R\le x^{1-\eta}\le n'/4$'' by ``$m\le R\le0.015\,n'/k\le n'/4$, since $k\ge35$ (Lemma~\ref{lem:conseq}(b))'',
and ``$12k\rho\le12kx^{1-\eta}/n'\le0.18$'' by ``$12k\rho\le12kR/n'\le0.18$''. The rest of Step~3, including
\eqref{eq:phibound}, follows as before: $1\le m<n'$ and $0<\rho\le\frac14$.

\emph{Step 6.} It is unchanged. The bound $12k\rho\le0.18$ is used only in it, for the factor
$(1-2\rho)^{-3k}\le\ee^{12k\rho}\le1.2$, and this is where $\rho$ must be small in terms of $k$. Its conclusion
is that the probability in \eqref{eq:prob} is at least $1/(10|H|(k+1)\sqrt m)>0$. For the existence of an
element of $\cN_R(x)$ only the positivity is needed: by Step~5(c), a pair $(B,I)$ with $|B|+|I|=R$ and
$n_{B,I}\equiv g\pmod{L'}$ gives an element of $\cN_R(x)$ by \eqref{eq:inN}, and such a pair exists because
the probability is positive.

\emph{Step 7.} The first display holds as it stands: the number of pairs, and so $|\cN_R(x)|$, is at least
$(n'/R)^{R-k}/(10D(k+1)\sqrt R)$; it uses $\rho^{-1}=n'/m\ge n'/R\ge1$, $2^k\ge1$, $|H|\le D$ and $m\le R$. The
rest of Step~7 is not used. It compares $\log(n'/R)$ with $\log(x/R)$ by means of (T6), which is dropped, and the
comparison fails for $R\asymp n'/k$, where $\log(n'/R)$ is about $\log k$ while $\log(x/R)=\log(x/n')+\log(n'/R)$.
\end{proof}

\subsection{A supply with a logarithmic loss}

\begin{definition}[Supply with a logarithmic loss]\label{def:splus}
Let $c\ge1$, $a\ne0$ and $e\ge1$ be integers, $0<\alpha<1$ and $C\ge1$ a real number. We say that
$S^{+}(c,a,e;\alpha,C)$ holds if $N_{c,a,e}(x;\alpha)\ge x/(\log x)^{C}$ for every sufficiently large real $x$.
\end{definition}

If $S^{+}(c,a,e;\alpha,C)$ holds, then $S(c,a,e;\alpha)$ holds.

\begin{lemma}[A published supply with a logarithmic loss]\label{lem:splus}
Let $a\ne0$ and $e\ge1$ be integers such that every prime factor of $e$ divides $a$. By \cite[Theorem~1]{BH}
there are an absolute constant $C_{\mathrm{BH}}$ and, for each non-zero $a$, a number $x_0(a)$ such that, for
$x\ge x_0(a)$ and $y\ge x^{0.2961}$,
\[
\#\{p\ \text{prime}:\ a<p\le x,\ \Pp(p-a)\le y\}\ >\ \frac{x}{(\log x)^{C_{\mathrm{BH}}}} ;
\]
and $C_{\mathrm{BH}}\ge1$. Then $S^{+}(1,a,e;\alpha,C)$ holds for every $\alpha$ with $0.2961\le\alpha<1$ and
every real $C>C_{\mathrm{BH}}$.
\end{lemma}

\begin{proof}
This is the argument of the proof of \cite[Lemma~6.1]{Mel}. If $p>|a|$ is a prime and $\ell$ is a prime
dividing both $p-a$ and $e$, then $\ell\mid a$, so $\ell\mid p$, which is impossible; so $\gcd(p-a,e)=1$ for all
primes $p>|a|$. By the displayed bound with $y=x^{\alpha}$, and since at most $\sqrt x$ primes are
$\le\sqrt x$, $N_{1,a,e}(x;\alpha)\ge x(\log x)^{-C_{\mathrm{BH}}}-\sqrt x\ge x(\log x)^{-C}$ for large $x$,
when $C>C_{\mathrm{BH}}$. That $C_{\mathrm{BH}}\ge1$ holds because the left-hand side is at most $\pi(x)$.
\end{proof}

For $a>0$ Lichtman's theorem gives, in the same way, $S^{+}(1,a,e;\alpha,C)$ for every $\alpha>15/(32\sqrt\ee)$
with some $C\ge1$ that is not specified; this is not used below. For the pairs with $a$ even or $b$ odd that are
not covered by Lemma~\ref{lem:splus}, the supply of \cite[Proposition~6.2]{Mel} is of the form $x^{1-o(1)}$, and
we do not have $S^{+}$ for them.

\subsection{Proof of Corollary~\ref{cor:least}}

We write $R$ for the number of prime factors, to avoid a clash with the number $k$ of Definition~\ref{def:param}.
Any squarefree integer with exactly $R$ prime factors is at least the product of the first $R$ primes, that is,
at least $\ee^{\theta(p_R)}$; this is the lower bound in (a) and (b), for every pair $(a,b)$. By the prime number
theorem, $\theta(p_R)=(1+o(1))R\log R$, and more precisely
$\theta(p_R)=R\log R+R\log\log R-R+o(R)$ (the prime number theorem with its classical error term, and the
expansion of $p_R$ of Cipolla; this is also used in \cite[p.~8]{WW}).

\begin{proof}[Proof of Corollary~\ref{cor:least}(a)]
Let $0<\eta<1$. A bound for some $0<\eta_0<\eta$ implies the bound for $\eta$, so we may assume $\eta<1-\alpha$.
Apply Theorem~\ref{thm:scale} with $c=1$, $u=b$, $v=1$, $M_0=1$, $\eps=\frac12$ and this $\eta$, and let $x_0$ be
its threshold. For an integer $R$ put $x:=R^{1/(1-\eta)}$, so that $R=x^{1-\eta}$. For $R$ large, $x\ge x_0$ and
$x^{\alpha}\log x\le R$ (as $\alpha<1-\eta$), so $R$ is in the range of the theorem, and
$|\cN_R(x)|\ge\exp(\frac12R\log(x/R))>1$. Let $n\in\cN_R(x)$. As in the proof of Theorem~\ref{thm:ab}(i), every
prime factor of $n$ exceeds $\sqrt x>2|ab|$ for large $R$, so $n$ is squarefree with $R\ge2$ prime factors,
composite, prime to $2ab$, $n>|b|$, and $|p-a|$ divides $n-b$ for every prime $p\mid n$; so $n$ is an
$(a,b)$-Carmichael number prime to $2ab$ with exactly $R$ prime factors, and $n\le x^{R}$. Hence $S_{a,b}(R)$
exists and $\log S_{a,b}(R)\le R\log x=R\log R/(1-\eta)$. With the lower bound this is the displayed inequality.
Since $\theta(p_R)/(R\log R)\to1$, the $\limsup$ of $\log S_{a,b}(R)/(R\log R)$ is at most $1/(1-\eta)$ for every
$0<\eta<1$, and its $\liminf$ is at least $1$; so the limit is $1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:least}(b)]
Let $C>C_{\mathrm{BH}}$ be real. By Lemma~\ref{lem:splus} with $e=|b|$, $S^{+}(1,a,|b|;\alpha,C)$ holds for
$\alpha=0.2961<\frac12$, and so $S(1,a,|b|;\alpha)$ holds; we apply Theorem~\ref{thm:far} with $c=1$, $u=b$,
$v=1$, $M_0=1$. Write $\lambda=\log x$. For large $x$ we have $N\ge x/\lambda^{C}$; then
$K=135x/(N\lambda)\le135\lambda^{C-1}$ and $k=\lceil6\log(300K^{+})\rceil\le6\log(300\cdot135)+6(C-1)\log\lambda+1
\le6(C-1)\log\lambda+65=:k^{*}(x)$, and $n'=N-3k\ge N/2\ge x/(2\lambda^{C})$, since $N\ge6k$ for large $x$. So
\[
0.015\,\frac{n'}{k}\ \ge\ g(x):=\frac{0.015\,x}{2\lambda^{C}\bigl(6(C-1)\log\lambda+65\bigr)} .
\]
The function $g$ is continuous and strictly increasing for large $x$, and tends to infinity; for each large
integer $R$ let $x=x_R$ be the number, in a half-line on which $g$ increases, with $g(x_R)=R$ ($k$ itself need not
be monotone in $x$, which is why $x_R$ is defined through $g$). Then $x_R\to\infty$, $R\ge x_R^{\alpha}\log x_R$ for large
$R$, and $R\le0.015\,n'/k$ at $x_R$, so by Theorem~\ref{thm:far} the set $\cN_R(x_R)$ is non-empty for large
$R$. As in part~(a), an element of it is an $(a,b)$-Carmichael number prime to $2ab$ with exactly $R$ prime
factors, at most $x_R^{R}$. So $S_{a,b}(R)$ exists and $\log S_{a,b}(R)\le R\log x_R$.

From $g(x_R)=R$ we get $\log x_R=\log R+C\log\lambda_R+\log\bigl(6(C-1)\log\lambda_R+65\bigr)+\log(2/0.015)$ with
$\lambda_R:=\log x_R$. Since $x_R^{1/2}\le R\le x_R$ for large $R$, $\lambda_R=\log R+O(\log\log R)$, so
$\log\lambda_R=\log\log R+o(1)$ and
\[
\log x_R=\log R+C\log\log R+O(\log\log\log R),
\]
(the $O$ would be $O(1)$ for a supply with $C=1$; here $C>C_{\mathrm{BH}}\ge1$). With $\theta(p_R)=R\log R+R\log\log R-R+o(R)$ this gives
\begin{align*}
\log S_{a,b}(R)-\theta(p_R)\ &\le\ R\log x_R-\theta(p_R)\\
&=\ (C-1)R\log\log R+O(R\log\log\log R).
\end{align*}
So $\limsup\bigl(\log S_{a,b}(R)-\theta(p_R)\bigr)/(R\log\log R)\le C-1$ for every $C>C_{\mathrm{BH}}$, which is
the upper bound of (b). The proof uses only $S^{+}(1,a,|b|;\alpha,C)$ for the constant $C$ that appears.
\end{proof}

\subsection{Proof of Corollary~\ref{cor:extremal}}

\begin{proof}
\emph{The unconditional inequalities.} Let $n$ be squarefree with $\omega(n)=r$. Then $n\ge\ee^{\theta(p_r)}$, so
$\log n\ge\theta(p_r)=(1+o(1))r\log r$ as $r\to\infty$, which gives $\omega(n)\le(1+o(1))\log n/\log\log n$ as
$n\to\infty$; so $\limsup\le1$. Next, all prime factors of $n$ are at most $\Pp(n)$, so
$\log n\le\theta(\Pp(n))\le\Pp(n)\log4$ (Chebyshev's bound, \cite[Chapter~XXII]{HW}), and so
$\log\Pp(n)\ge\log\log n-\log\log4$; so $\liminf\ge1$.

\emph{The inequalities that rest on GRH.} By Lemma~\ref{lem:supply}(a) with $a=e=1$, $S(1,1,1;0.2961)$ holds,
and $0.2961<\frac12$. Let $0<\eta<1-0.2961$. Exactly as in the proof of Corollary~\ref{cor:least}(a), with
$a=b=1$, $\eps=\frac12$ and $x:=k^{1/(1-\eta)}$, for every large integer $k$ there is a Carmichael number $n_k$
with $\omega(n_k)=k$, all prime factors in $(\sqrt x,x]$, and $n_k\le x^k$. Then
$\log n_k\le k\log x=k\log k/(1-\eta)$, and $\log n_k\ge\theta(p_k)\ge k$ for large $k$, so
$\log\log n_k\ge\log k$. Hence
\begin{align*}
\frac{\omega(n_k)\log\log n_k}{\log n_k}\ &\ge\ \frac{k\log k}{k\log k/(1-\eta)}=1-\eta,\\
\frac{\log\Pp(n_k)}{\log\log n_k}\ &\le\ \frac{\log x}{\log k}=\frac1{1-\eta}.
\end{align*}
The numbers $n_k$ tend to infinity with $k$. So $\limsup\ge1-\eta$ and $\liminf\le1/(1-\eta)$ for every such
$\eta$; letting $\eta\to0$ gives $\limsup\ge1$ and $\liminf\le1$.
\end{proof}

\section{Formal verification}\label{sec:formal}

The statements of Theorems~\ref{thm:scale} (in two forms; see the end of this section), \ref{thm:range},
\ref{thm:ab}, \ref{thm:factor}, Corollaries~\ref{cor:large}, \ref{cor:2b}, \ref{cor:least} and~\ref{cor:extremal},
Lemmas~\ref{lem:binom}(i), \ref{lem:mean}, \ref{lem:corr} and Proposition~\ref{prop:fourier} have been
written in Lean~4 (version~4.33.1, with Mathlib), together with the definitions they use: the set
$\cN_R(x)$ of Definition~\ref{def:N}, the count $C_{a,b}(T;R)$, the probability of
Proposition~\ref{prop:fourier}, and the functions $\Phi_\chi$. They form, with the statement of the theorem of
Larsen and Wright \cite[Theorem~1]{LW} and the two computational results of \cite{AGHS} quoted in
Section~\ref{sec:intro}, a project of twenty theorems of the Prove2Me platform, in the namespace
\tn{ABCarmichaelOmega}: the thirteen with which the project was submitted, and seven added to it on 25 December
2026 for the statements of this version. The project imports the definitions of the formal
version of \cite{Mel} ($(a,b)$-Carmichael numbers, the statement GRH, the supplies $S(c,a,e;\alpha)$,
admissible primes and the exceptional set $\cX$), and the statements of Lemmas~\ref{lem:binom}(ii),
\ref{lem:few} and~\ref{lem:supply} are theorems of the platform that were proved earlier, in
particular for \cite{Mel}. The formal statements were compared
with the hand proofs from which this paper is written, and with the sources for the results of other
authors, by sessions that had not written them; the correspondence in Table~\ref{tab:formal} was then checked
statement by statement against the Lean statements and the text of this paper, by the session that wrote the
text; two later reviews compared the rows for the results of this paper again, and not the three rows for
results cited from other authors. The seven statements added later were compared with this version, before any
proof of them was written, by a review of their Lean statements by a session that had not written them; their
rows in Table~\ref{tab:formal} are those of that review.

\emph{As of 25 December 2026 (04:58 UTC), eighteen of the twenty theorems of the project are proved on the
platform, that is, accepted by its verifier, and two are not.} The eighteen are the theorems of
Table~\ref{tab:formal} in the namespace \tn{ABCarmichaelOmega} other than the two computational results of
\cite{AGHS}; among them are the formal statements of Theorems~\ref{thm:scale} (in both forms), \ref{thm:range},
\ref{thm:ab}(i)--(iii), \ref{thm:factor} and of Corollaries~\ref{cor:2b}, \ref{cor:least} and~\ref{cor:extremal}. The two that are not proved are those computational results: the paper \cite{AGHS} prints
no factorisations, so that no formal proof of them is in reach. The proofs are divided into forty-two auxiliary theorems of the project, all proved; in all, sixty
proofs were submitted, and sixty were accepted. The platform's status for the project as a whole reads
Proved, although those two theorems remain open. The project and its auxiliary theorems were made public
on the platform on 25 December 2026; the seven theorems added that day were proved before they were made
public, and were made public with their proofs. Lemmas~\ref{lem:Qmean}, \ref{lem:eventually},
\ref{lem:conseq}, \ref{lem:upper}, \ref{lem:weak}, \ref{lem:splus} and Theorems~\ref{thm:core}, \ref{thm:far}
have no formal statement of their own; parts of some of them, or steps of their proofs, are among the auxiliary
theorems. Lemma~\ref{lem:grh} also has no formal statement in this form: the formal version of \cite{Mel} has a theorem
for its Lemma~3.1 in a more general form, with the main term written as an integral, and the project does not
state the lemma in the form (3.5), (3.6).

The formal proofs were written by the AI systems named in the disclosure below, at the author's direction,
against the statements of a draft of the project; the project was submitted with those statements unchanged, so
the proofs changed none of them. The same holds for the seven statements added later: they were published as
that review left them, before their proofs. The proofs
also rest on Mathlib and on public theorems of other projects of the platform, some of them written by others.
For the project's own statements, this is a machine check of the mathematics by systems that also wrote it, not
a reading by other people. Before submission, a review by a model session that had taken no part in writing the
proofs examined thirty-one of the thirty-two: all but the proof of the Larsen--Wright statement, which was
written later and was not part of that review. It found the chain of imports closed (every theorem imported is
a theorem of the project or a proved public theorem, and there is no cycle) and the proofs in the order of
dependencies of the hand proofs, with recorded deviations in numerical constants only; a text search of their
sources, with comments removed, found no use of \tn{sorry}, \tn{native\_decide}, \tn{axiom}, \tn{implemented\_by}
or similar commands (three of the files raise Lean's heartbeat limit); and it matched each of the thirty-one, by
its checksum, to the record of a compilation made by the session that wrote the proofs, in which each compiled with
the standard Lean toolchain (version~4.33.1) and Mathlib against the statements of the theorems it imports. The proofs that the platform now holds are
identical, text for text, to the files so reviewed and, for the Larsen--Wright statement, to the file submitted.
The twenty-eight proofs of the seven theorems added later and of their twenty-one auxiliary theorems were not
reviewed in this way. Each was compiled before submission with the same toolchain against the statements of the
theorems it imports, a text search of each found none of the commands listed above (four of them raise Lean's
heartbeat limit), and the platform's verifier accepted each at its first submission (seven of them, reductions to
imported theorems, as sketches that became proofs when those theorems were proved); the files it holds are
identical to those compiled. A model session that had not written them compared their explanations, and the
natural-language statements of the auxiliary theorems, with the Lean statements; the texts were corrected
before they were made public.

\emph{What the proved statements rest on.} In the formal statements GRH is an explicit hypothesis, the
statement of GRH of the formal version of \cite{Mel}: $L(s,\chi)\ne0$ for every Dirichlet character $\chi$
and every $s$ with $\re s>\frac12$, the point $s=1$ being excepted when $\chi$ is principal. Three of the
eighteen proved theorems rest on the platform's formal proof of GRH, which has not been refereed.
\begin{itemize}
\item The formal proof of Theorem~\ref{thm:ab}(iii) imports the theorem stating Lemma~\ref{lem:supply}(a).
The platform's proof of that theorem is the route described in \cite[Section~10]{Mel}: it passes through the
platform's formal proof of GRH and a formalisation of a theorem of Hughes, and not through the theorems of Baker
and Harman and of Lichtman. So the formal count of Theorem~\ref{thm:ab}(iii) rests on that proof.
\item The formal proof of Corollary~\ref{cor:2b} imports the same theorem for its lower bound, and so rests on
that proof in the same way. Its upper bound does not use the hypothesis GRH.
\item The formal proof of the Larsen--Wright statement is not their proof. Their theorem is unconditional and is
proved by another construction. The formal proof deduces it from the formal count of Theorem~\ref{thm:ab}(ii) at
$a=b=1$, from the theorem of the platform that a number is a Carmichael number if and only if it is a
$(1,1)$-Carmichael number, and from the platform's formal proof of GRH, which discharges the hypothesis of that
count. It therefore holds only as far as that proof does.
\end{itemize}
The other fifteen proved theorems take GRH as an explicit hypothesis or do not need it. This was checked by a
walk of their full dependency closures, which follows the accepted proofs, the theorems that the statements import
and the theorems that definition files import: none of the fifteen, and none of the forty-two auxiliary theorems,
has the platform's formal proof of GRH in its closure. These fifty-seven theorems were also compiled outside the
platform, with the standard Lean toolchain (version~4.33.1) and Mathlib and with every platform theorem and
definition on which they rest (158 theorems of the platform, the fifty-seven included, and 24 definition files), with no error; each depends on the axioms \tn{propext},
\tn{Classical.choice} and \tn{Quot.sound} only. The three theorems that rest on the platform's formal proof of GRH
were not compiled outside the platform. The walk and the compilation were made by a model session that had taken
no part in writing the proofs, for the first thirteen theorems and their auxiliary theorems and again, in the same
way, for the twenty-eight added later. The project's page on the platform is \url{https://prove2.me/missions/b6c50f1a-86a4-429c-8c5c-cc563437ce8e}. The Lean files of these statements and proofs are in the public repository
\url{https://github.com/vincentmele/math-proofs} (folders \texttt{lean/} and \texttt{prove2me/abcarmichael-omega/}):
for the fifty-seven with every platform theorem and definition they rest on, for the three that rest on the
platform's formal proof of GRH their statements and accepted proofs only, and for the two computational results
of \cite{AGHS} their statements.

Table~\ref{tab:formal} gives, for each statement that has one, its formal name and status. ``Same'' means that the
formal statement says what the statement of this paper says, with the conventions of Lean (natural numbers;
$\omega(n)$ written as the number of prime factors; ``for all large $x$'' written with an explicit
threshold; counts as cardinalities of finite sets; $\eps>0$ throughout).

\begin{table}[!htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Formal name & Relation; status\\
\midrule
Theorem~\ref{thm:scale} & \tn{scale\_count\_wide} & same; proved\\
 & \tn{scale\_count} & the case $\eta=\alpha$; proved\\
Corollary~\ref{cor:large} & \tn{counting\_proposition\_exact} & same; proved\\
Theorem~\ref{thm:ab}(i) & \tn{count\_of\_supply} & same; proved\\
Theorem~\ref{thm:ab}(ii) & \tn{count\_beta0} & same; proved\\
Theorem~\ref{thm:ab}(iii) & \tn{count\_rad} & same; proved$^{\S}$\\
Theorem~\ref{thm:factor} & \tn{prescribed\_factor} & same; proved\\
Theorem~\ref{thm:range} & \tn{whole\_range\_count} & same; proved\\
Corollary~\ref{cor:2b} & \tn{conj2b\_in\_range} & same; proved$^{\S}$\\
Corollary~\ref{cor:least}(a) & \tn{least\_exact\_omega} & same; proved\\
 & \tn{least\_exact\_omega\_parity} & $a$ even or $b$ odd; proved\\
Corollary~\ref{cor:least}(b) & \tn{least\_exact\_omega\_log\_loss} & form of its proof$^{\|}$; proved\\
Corollary~\ref{cor:extremal} & \tn{extremal\_carmichael} & same; proved\\
Lemma~\ref{lem:few} & \tn{ABCarmichael.few\_exceptional} & same$^{*}$; earlier$^{\dagger}$\\
Lemma~\ref{lem:supply}(a) & \tn{ABCarmichael.published\_supply} & same; earlier$^{\dagger}$\\
Lemma~\ref{lem:supply}(b) & \tn{ABCarmichael.supply\_corollary} & its part (a); earlier$^{\dagger}$\\
Lemma~\ref{lem:binom}(i) & \tn{binomial\_mode} & same; proved\\
Lemma~\ref{lem:binom}(ii) & \tn{mme\_two\_pow\_le\_succ\_mul\_}\\
 & \quad\tn{central\_choose} & same; earlier$^{\dagger}$\\
Lemma~\ref{lem:mean} & \tn{mean\_of\_product} & same; proved\\
Lemma~\ref{lem:corr} & \tn{weighted\_correction\_primes} & same$^{*}$; proved\\
Proposition~\ref{prop:fourier} & \tn{exact\_size\_fourier} & same; proved\\
\cite[Theorem~1]{LW} & \tn{larsen\_wright\_theorem\_1} & cited$^{\ddagger}$; proved$^{\P}$\\
\cite{AGHS}, every $k\le19\,565\,220$ & \tn{aghs\_every\_k} & cited$^{\ddagger}$; not proved\\
\cite{AGHS}, $10\,333\,229\,505$ factors & \tn{aghs\_10333229505\_factors} & cited$^{\ddagger}$; not proved\\
\bottomrule
\end{tabular}
\caption{The formal counterparts of the statements of this paper, with their status on 25 December 2026,
04:58 UTC (``proved'': accepted by the verifier of the platform; the forty-two auxiliary theorems, whose names are
internal labels, are not listed). The names are in the namespace
\tn{ABCarmichaelOmega}, except those shown with another prefix and \tn{mme\_two\_pow\_le\_succ\_mul\_central\_choose},
which are theorems of earlier projects of the platform. ``Same$^{*}$'': the absolute constants $C_1$, $X_0$ of
Section~\ref{ss:setting} appear in the formal statement as ``there are $C_1\ge1$ and $X_0$ such that'', in
front of the statement. $^{\dagger}$A theorem proved on the platform in an earlier project.
$^{\ddagger}$A statement of other authors, not used here. $^{\S}$The formal proof rests on the platform's
formal proof of GRH (see the text). $^{\P}$The formal proof is not the proof of \cite{LW} and rests on the
platform's formal proof of GRH (see the text); it was not part of the review before submission. $^{\|}$Part (b)
in the form of its proof: with the supply $S^{+}(1,a,|b|;\alpha,C)$ of Definition~\ref{def:splus} as a hypothesis,
in place of Lemma~\ref{lem:splus}.}\label{tab:formal}
\end{table}

\emph{This version.} The statements of this version that are new are Theorem~\ref{thm:far}, Lemmas~\ref{lem:weak}
and~\ref{lem:splus}, and Corollaries~\ref{cor:least} and~\ref{cor:extremal}; Theorems~\ref{thm:scale},
\ref{thm:core}, \ref{thm:range}, Lemma~\ref{lem:eventually} and Corollary~\ref{cor:2b} are changed, as is
Definition~\ref{def:param} (the upper end of the range of $R$ is $x^{1-\eta}$ and not $x^{1-\alpha}$, and the
interval of Corollary~\ref{cor:2b} is $(\alpha_0,1)$ and not $(\alpha_0,1-\alpha_0)$). Theorems~\ref{thm:scale}
and~\ref{thm:range} and Corollaries~\ref{cor:2b}, \ref{cor:least} and~\ref{cor:extremal} are stated and proved in
Lean as described above, Corollary~\ref{cor:least}(b) in the form of its proof; Theorem~\ref{thm:far},
Lemmas~\ref{lem:weak}, \ref{lem:splus}, \ref{lem:eventually} and Theorem~\ref{thm:core} have no formal statement
of their own. The formal theorem \tn{scale\_count}, with the upper end $x^{1-\alpha}$, is the case $\eta=\alpha$ of
Theorem~\ref{thm:scale}, the form in which the project was submitted; \tn{scale\_count\_wide} is
Theorem~\ref{thm:scale} as stated here.

\clearpage
\section*{Versions}

Version of 25 December 2026: the first version, DOI 10.5281/zenodo.25622089. Version of 26 December 2026 (this
version): the paragraph of Section~\ref{ss:credit} on the literature now takes account of Granville and Pomerance's
Corollary~5, which is conditional on their Conjecture~4 \cite[pp.~901 and~904]{GP}; the earlier version said that no
lower bound for $C_k(x)$ with $k$ growing had been stated, conditional or not. There is no other change.

\section*{AI assistance disclosure}

This work was carried out with Anthropic's Claude models, working as research agents under the
author's direction. The models proposed the arguments, wrote the proofs and the text, checked the
numerical constants of the proofs with PARI/GP, wrote the Lean formalisations described in
Section~\ref{sec:formal}, which were submitted to the Prove2Me platform at the author's direction, and
reviewed one another's work in separate sessions. The author set the questions, directed the work and is responsible for the content. The proofs, in the form from which this
paper was written, have been checked by an independent model session; they have not been refereed.

\end{document}